\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Clock-Free Asynchronous Live-UC Sourceless Device-Independent Post-Quantum MPC with Adaptive Corruptions},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={The personal-deadline Q2 criterion, interleaved invocations and public markers},
  pdfkeywords={asynchronous MPC, universal composability, device independence, adaptive security}
}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Bin}{Bin}

\title{\Large\bfseries
Clock-Free Asynchronous Live-UC\\
Sourceless Device-Independent Post-Quantum MPC\\
with Adaptive Corruptions\\[.45em]
{\normalfont\large The Personal-Deadline \(Q_2\) Criterion, Interleaved Calls and Public Markers}}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We characterize statistical live-UC multiparty computation (MPC)
with adaptive corruptions on asynchronous authenticated public links.
Evaluation uses every still-honest input. One recipient can act on a
private output while another waits indefinitely, even for an abort.
We require correct completion with ideal equipment under every fair
all-honest schedule. With arbitrary joint normal states of commuting
devices, the simulation bound holds at every finite observation.
A party's deadline is its local erasure as a helper, before dispatch.
For \(k\ge3\), feasibility for all circuits is equivalent to \(Q_2\) at
these deadlines. No two permitted early sets may cover the parties.
An early threshold \(t\) is feasible exactly when \(2t<k\), with up
to \(k-1\) total corruptions. A single input-free device invocation per site
supplies disjoint records for a polynomial roster of interleaved
calls with adaptive inputs. For a nondecreasing total cap \(b(m)\)
after \(m\) distinct authenticated marker posts, iteration from
\(b(0)\) gives the exact test \(2u_\infty<k\). For binary copying, honest
error \(\varepsilon\) and pending probability \(\beta\) under silence
satisfy \(2\varepsilon+\beta\ge1\). The construction needs no clock,
common reference string, random oracle, trusted quantum source,
rewinding or computational assumption.
\end{abstract}

\begin{center}
\small
\begin{tabularx}{.96\linewidth}{@{}lYr@{}}
\toprule
Result & Decisive event & Proof\\
\midrule
Personal deadlines & Party \(i\) erases its helper data at \(H_i\).
& \S\ref{sec:prep}, \S\ref{sec:composition}, \S\ref{sec:necessity}\\
Interleaved calls & A takeover reveals all live calls together.
& \S\ref{sec:composition}\\
Public markers & The first honest author posts a marker.
& \S\ref{sec:markers}\\
Pending outputs & A delayed sender resumes after a finite wait.
& \S\ref{sec:pending}\\
\bottomrule
\end{tabularx}

\medskip
\textsc{Preprint}\quad Asynchronous v1.1.0\quad\(\cdot\)\quad
\href{https://github.com/zxcipo753/clock-free-asynchronous-uc-sourceless-di-pq-mpc/tree/27a9b880f7417f74e5f7fe3a955039f3dd50381d}{GitHub \texttt{27a9b880}}
\end{center}

\clearpage
\tableofcontents

\medskip
\noindent\textbf{Reading guide.}
The positive proof separates two changes of distribution. At the stock
cut, Lemma~\ref{lem:stock} accounts for a helper lost before its peers
receive its packets. At the input cut, Lemma~\ref{lem:joint} identifies
what can still be sampled after erasure. The online simulator uses these
facts at actual local events. Equations~\eqref{eq:stock},
\eqref{eq:call} and~\eqref{eq:total} give the errors. The converse starts
directly from the service in Section~\ref{sec:model} and can be read
independently of the construction.

\medskip
\noindent\textbf{Notation.}
\begin{center}
\small
\begin{tabularx}{.96\linewidth}{@{}lY@{}}
\toprule
Symbol & Meaning\\
\midrule
\(H_i,\ I(r),\ K\) & Personal erasure, phase installation and stock-guard installation.\\
\(C_{\mathrm{early}},C_{\mathrm{now}}\) & Permanent early losses and current total losses.
At \(K\), late losses are \(L\) and survivors are \(W\).\\
\(H,H^+\) & Parties honest at a guard and those clearing it.\\
\(e,\widehat e\) & Original frozen field and installed field. A hat always denotes installation.\\
\(B_{\mathrm{edge}},n,n_{\mathrm{sel}}\) & Bit capacity per edge, squares per edge and bits per selector string.\\
\(\mathcal K,\dist\) & Standard-form pairing and half-predual distance on classical blocks.\\
\bottomrule
\end{tabularx}
\end{center}
\clearpage

\section{Results and personal deadlines}\label{sec:results}

A party has finished preparing its messages but has sent none of them.
What can a corruption at this instant reveal? Its public outbox is
available, and the new controller might even arrange for another packet
to arrive first. The masks it used to help two other parties may already
be gone. This distinction lets an asynchronous protocol dispense with
an honest majority well before any application uses its inputs.

Let \(P=\{1,\ldots,k\}\), with \(k\ge3\) polynomial in the security
parameter \(\lambda\). The public task is a Boolean circuit with XOR,
AND and constants. Each party has a private classical input and a
private list of output occurrences. Wires may have arbitrary fanout.
Empty lists and repeated outputs are allowed. Addition of bits is in
\(\mathbb{F}_2\). All links are public, point to point and authenticated at
the immediate sender. Our live universally composable (live-UC)
interface separates feedback from progress. A recipient may use a
private result to choose the next call while another recipient has
yet to take its final turn. Under faults a missing frame can prevent
even a decision to abort.

\paragraph{Which service?}
Appan, Heath and Ren~\cite[Definition~3, p.~6]{ahr} require each
honest party to decide under selective abort. Ji and Song~\cite{js}
use common-set selection at \(n=3t+1\). Here admission fixes all
original inputs, evaluation includes every still-honest input and
a controller may wait for every required frame. The bounded roster
below shares one authority record and disjoint stock across calls.
It supplies no generic parallel-composition or common-core compiler
of the kind considered by Cohen, Forghani, Garay, Patel and
Zikas~\cite[Sections~1.2, 3--4]{cfgpz}.

For each preparation, designate an atomic local operation \(H_i\) at
party \(i\). In our construction it reads the installed second inbox,
uses each incident key for all the helper and owner roles of \(i\), erases
its helper copies and freezes its third outbox. Posting begins later.
The \emph{early set} contains each party taken over before it performs
its own \(H_i\) honestly. This includes a loss at entry or while waiting.
Every other takeover is late. Early membership is permanent. A party
lost early cannot remove itself from the set by deleting data later.

\paragraph{Parameters and cost.}
Take \(\lambda\) a positive integer. Along an asymptotic sequence,
bound the party count, public names, circuit description lengths
(including XOR gates) and per-name capacities by polynomials in
\(\lambda\). Count active events and work, including message lengths.
Passive delay costs no work. Integer thresholds \(0\le t<k\) and polynomial
lists of maximal sets give polynomial work in these resources.
For a longer list charge its full expanded length as an additional
public resource, including in the local transition and simulator
bounds. For an arbitrary succinct family the result then asserts
existence, without an efficiency claim in the succinct length.

\paragraph{Realization.}\label{def:realization}
For the service of Section~\ref{sec:service}, statistical live-UC
realization requires both of the following.
\begin{enumerate}
\item For the forwarding adversary there is one causal simulator,
independent of the exterior, for every allowed input and joint normal
state, live context, admissible schedule and finite stopping observation.
Both experiments enforce the same externally recorded history of
actual takeovers and admissibility. Compare stopped prefixes, accessible
residual systems and rights, reports including held outboxes, and
private releases at their recipients, allowing unrestricted subsequent
tests. One negligible bound in the distance of Section~\ref{sec:form}
holds uniformly over these choices and all finite observation budgets.
No fairness is needed.
\item With ideal equipment and everyone honest, under every fair
schedule of activations, admission notices and packet deliveries,
all admitted calls deliver correctly except with negligible probability.
Wrong output, abort and nontermination all count as failures.
\end{enumerate}
With faults the service allows selective abort and indefinite pending.
Input-free preparation never consults application inputs. Its failures
may still correlate with their labels through the initial state.
Read the criteria below pointwise for the construction and the finite
obstructions, and eventually in \(\lambda\) for negligible-error feasibility.

\begin{theorem}[Personal deadlines]\label{thm:personal}
Let \(\mathcal{A}\) be a nonempty downward-closed family of proper subsets of
\(P\). Allow every permanent adaptive schedule whose accumulating early
set belongs to \(\mathcal{A}\), with arbitrary late losses up to \(k-1\) total.
A statistical live-UC realization for all circuits exists exactly when
\begin{equation}\label{eq:q2}
  Q_2(\mathcal{A})\quad\Longleftrightarrow\quad
  U\cup V\ne P\quad\text{for all }U,V\in\mathcal{A} .
\end{equation}
For a threshold \(t\) this is \(2t<k\). The largest early cap is
\(\lfloor(k-1)/2\rfloor\), and the total may grow to \(k-1\) as
individual parties retire.
\end{theorem}

The two uses of~\eqref{eq:q2} are dual. Outside each union of two
maximal sets a party can multiply the corresponding components
in~\eqref{eq:share}. If \(U,V\) cover \(P\), downward closure permits
both \(U\) and \(P\setminus U\) at entry. Infinitely recurring covers
suffice for the asymptotic obstruction. Section~\ref{sec:comparisons}
separates the statistical limit from the efficient observation required
of each candidate for computational necessity.

\begin{theorem}[Multiple interleaved invocations]\label{thm:many}
Under \(Q_2(\mathcal{A})\), one input-free preparation using one
joint device invocation per site realizes a polynomial roster of
separately named, arbitrarily interleaved calls in the sense above.
Circuits within public capacities,
inputs and the order of admissions may depend on earlier results.
The early rule applies once to this preparation. Even after \(k-1\)
losses a newly admitted call may use its reserved stock. One causal
simulator works at every finite admissible observation, with error at most
\(\min\{1,\varepsilon_{\mathrm{stock}}+\sum_a\varepsilon_{\mathrm{call},a}\}\) over the public names \(a\).
The honest completion clause applies jointly to all admitted calls.
\end{theorem}

\begin{theorem}[Public-marker fixed point]\label{thm:markers}
Use the detached authenticated markers of Section~\ref{sec:markers}.
After \(m\) distinct authors have posted, let the cap on \emph{total}
corruptions be \(b(m)\), where
\(b:\{0,\ldots,k\}\to\{0,\ldots,k-1\}\) is nondecreasing. Put
\[
 u_0=b(0),\qquad u_{r+1}=b(u_r),\qquad u_\infty=\lim_{r\to\infty}u_r .
\]
Realization for all circuits under this policy is equivalent to
\(2u_\infty<k\).
Every set of size at most \(u_\infty\) can be taken over before any
honest work. The construction keeps the early set within this bound.
\end{theorem}

\paragraph{Example.}
For \(k=5\), parties 4 and 5 may be lost at entry. Then 1 and 2 can
be lost immediately after their respective \(H_i\), while 3 still
waits. At this point only 3 remains honest. Taking 3 in place of 2
before \(H_3\) would be a third early loss. With a public cap that
jumps from two to four, three distinct marks suffice to permit the jump.
The two initially corrupt parties could have posted two marks on their own.

To see the cost of early erasure, instead let two owners survive
and take their helper \(i\) just after \(H_i\), before its first post.
Its helper copy is gone but its frozen outbox is visible. With agreeing
key copies, changing just one installed bit to \(\widehat c_i=c_i+1\)
gives \(\xi=1\) in~\eqref{eq:offset}. The honest holder then has
\(L_x+1\) in place of the verifier's \(L_x\) in~\eqref{eq:lookup}.
The simulator must reproduce even this honest rejection.

\paragraph{Scope and version history.}
The original asynchronous release was v1.0.0 on January 1, 2027
\cite{pw-v100}. Its version DOI is \texttt{10.5281/zenodo.25862638}.
The concept \texttt{10.5281/zenodo.25862637} covers the series.
The source for asynchronous v1.1.0 is the GitHub revision
\href{https://github.com/zxcipo753/clock-free-asynchronous-uc-sourceless-di-pq-mpc/tree/27a9b880f7417f74e5f7fe3a955039f3dd50381d}{\texttt{27a9b880f7417f74e5f7}\allowbreak\texttt{fe3a955039f3dd50381d}}.
The earlier synchronous v1.1.0~\cite{pw-sync} proves the common-time
helper result. Here each site retires before dispatch and the
distributional comparison accounts for intervening takeovers.
Section~\ref{sec:context} locates the inherited proofs by version.

There is no clock, synchronized start, simultaneous send or private
channel. Sufficiency uses no common reference string, random oracle
(even with quantum access), trusted quantum preparation, rewinding or
computational assumption. Controllers require private coins, isolation
and irreversible erasure.

\section{Live service and asynchronous execution}\label{sec:model}

\subsection{Local authority and normal instruments}\label{sec:ports}

A controller has private classical memory and independent fresh fair
coins. There is no recoverable random tape. Each local transition may
perform polynomial work, freeze a whole outbox and delete private
data irreversibly. External actions can intervene between any two
posts, or between a transition and the first post. They cannot
interrupt that transition.

Each site has one isolated quantum port for the preparation. It takes
one entire classical question word and returns a finite answer by a
total normal instrument, allowing local defaults. It may measure
jointly across peers and coordinates. The controller permanently
retires the port at collection. A takeover before collection transfers
the unused port and its rights. A takeover afterwards has no access to
discarded device memory. Nothing is copied. A device that can block
outside the total interface could of course prevent progress.

Use commuting unital von Neumann algebras on a common Hilbert space
for the ports and exterior, with arbitrary centers and an arbitrary
joint normal state. This includes nontracial and Type~III algebras. Include any reference and correlations with
private classical input labels. Each outcome adjoint pulls local
observables back into the designated input algebra. Their sum is
unital and fixes the joint remote algebra pointwise, also at matrix
levels, including the allowed subsequent exterior tests. Authority
over a system may change. The exterior may operate jointly on the
systems it controls.

\subsection{Locality, distance and the standard form}\label{sec:form}

\paragraph{Remote operations.}
Here is the locality calculation used below. Write
\(\Phi((X_a)_a)=\sum_a T_a(X_a)\) for the unital completely positive
map on the outcome direct sum. On the diagonal copy of a remote
operator \(D\), both Schwarz defects vanish. In a Stinespring
representation \(\Phi(X)=V^*\pi(X)V\), the first defect is
\[
  \bigl(\pi(D)V-VD\bigr)^*\bigl(\pi(D)V-VD\bigr).
\]
Use the same identity for \(D^*\) and insert the outcome projection.
It follows that \(T_a(DX)=D T_a(X)\) and \(T_a(XD)=T_a(X)D\).
For fixed classical controls the joint probabilities of retired-port
effects and exterior outcomes therefore use their commuting product.
Adaptive exterior tests pull back along each branch to effects on the
exterior. No tensor decomposition or trace is required.

\paragraph{Subnormalized histories.}
A branch carries a positive normal functional at its original mass.
For classical blocks \(z\) use
\[
  \dist(\mu,\nu)=\tfrac12\sum_z\|\mu_z-\nu_z\|_* ,
\]
where \(\|\cdot\|_*\) denotes predual norm. By duality against
self-adjoint contractions, any common normal continuation, including
restriction to an event, contracts this distance. Two positive
substates each of mass at most \(p\) cost at most \(p\). These
observations let us work at a cut without dividing by its probability.

\paragraph{Pairing.}
Use Haagerup's standard form~\cite{haagerup} of a von Neumann
algebra \(M\) (see~\cite{takesaki} for modular theory), with
conjugation \(J\) and natural cone
vector \(\Omega\) of a state \(\omega\). Thus \(JMJ=M'\) and
\(J\Omega=\Omega\). With inner products linear on the right put
\[
 \mathcal K(X,Y)=\langle\Omega,XJYJ\Omega\rangle,\qquad X,Y\in M .
\]
This form is linear in \(X\), conjugate linear in \(Y\) and positive
semidefinite. Indeed \(XJXJ\) preserves the self-dual cone,
so the diagonal is real and nonnegative. Polarization gives symmetry
under conjugation, \(\mathcal K(X,Y)=\overline{\mathcal K(Y,X)}\).
For positive \(X,Y\), commutation gives \(\mathcal K(X,Y)\ge0\).
For arbitrary \(X\), Cauchy--Schwarz on \(X^*\Omega,JX\Omega\)
and the arithmetic mean give
\begin{equation}\label{eq:form}
 \mathcal K(X,X)\le \tfrac12\bigl(\omega(X^*X)+\omega(XX^*)\bigr).
\end{equation}
Consequently the diagonal \(\mathcal K\)-values of a positive operator-valued
measure (POVM) sum to at most one, since each effect dominates its
square.

An exterior POVM commuting with \(M\) can be transported to \(M'\)
for joint probability calculations. In the joint GNS representation
compress it to the cyclic subspace for \(M\), use the cyclic isometry
to \(\overline{M\Omega}\), and assign a fixed outcome on the orthogonal
complement. Both subspace projections reduce \(M\). This argument
allows nonfaithful states. If \(W_z\in M\) are positive and sum to at
most the identity and \(F_z\) is the transported POVM, the success
mass for guessing the label is bounded by
\begin{equation}\label{eq:guessform}
 \sum_z \langle\Omega,W_z F_z\Omega\rangle
 =\sum_z \mathcal K(W_z,JF_zJ)
 \le\left(\sum_z \mathcal K(W_z,W_z)\right)^{1/2}.
\end{equation}
Here Cauchy--Schwarz on the direct sum of the forms uses
\(\sum_z\mathcal K(JF_zJ,JF_zJ)\le1\). One may transport a different measurement for each public question.

\subsection{The ideal call and the security experiment}\label{sec:service}

Fix a public roster of names and capacities. A fresh admission fixes
a circuit, its public description and all original private inputs.
The local notices may arrive at different times. A controller waits
for its own notice before working on that call. The scheduler may
interleave admissions, deliveries, local activations, releases,
takeovers and unrelated protocols. Ordinary notices reveal their
labels and lengths. The environment may retain quantum side
information, communicate live with the adversary and immediately
use private results.
Admission and actual authority changes are service operations.
The protocol does not implement a global admission oracle over the links.

\begin{description}
\item[Corruption.] Each actual takeover is recorded by the service
independently of the simulator's declarations. It is permanent and
common to all calls. The real report includes original inputs,
retained results, live private work, unused stock, waiting buffers,
held outboxes, installed entries, local statuses and unused equipment
rights. Future inputs of a lost party become known at admission.
A repeated request yields no second honest state. The simulator and
exterior know the actual takeover history. Honest controllers receive
no such notifications.

\item[Evaluation.] The simulator may stop a call before evaluation.
Otherwise it submits once, for exactly the parties then corrupt.
The service fills every other coordinate from the original inputs
and fixes the vector forever. It gives the simulator the prescribed
lists of the then corrupt parties and, at every later takeover, the
newly corrupt party's prescribed list, even if suppressed. The original
input becomes available on takeover. There is no leakage of an honest
input, including a selector choice, before submission.

\item[Release.] Each honest output begins pending. The simulator may
authorize the complete prescribed list or abort once per recipient.
Before evaluation only a call stopped with abort can release abort.
The recipient gets the result privately. Only release status is
public. With no corruption only an input-free preparation failure
can justify abort. Withholding may leave any release pending.

\item[Physical interface.] The simulator has exactly the input-free
one-use instrument interfaces of honest preparation, with the same
retirements and transfers of authority. It gets no trapdoor,
purification or extra description of the state. The untrusted source
may place corrupt-side systems in exterior memory. A live exterior
may operate private controllers behind a forwarding adversary.
There is no privileged channel to that exterior.
\end{description}

Apply the \hyperref[def:realization]{two realization clauses}
to exactly these interfaces. Connecting any real adversary to the
forwarder as part of the exterior preserves each allowed action,
including its private memory and feedback, so the same simulator
suffices. No other honest controller's workspace is accessible.

\subsection{Packets, locks and installations}\label{sec:packets}

A phase is an address in a public program. It has no duration.
Index a directed slot by preparation or call name, phase, sender,
recipient, purpose and length. The first correctly framed entry wins,
even if early. Ignore outer garbage and duplicates. A malformed field
inside a frame gets a deterministic default and a failure flag.
A missing frame causes a wait. An honest post is immutable in transit,
but a new post after takeover of its author may win the race. Self
entries are local. Future buffers are inert. Keep the public history
and framing state. For the application, on local failure erase the
affected private work and continue with inactive frames. Never retry
an attempted opening.

The following implementation uses one data frame and one receipt per
directed pair in each phase. No fixed order of parties is needed.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Local action at \(i\) & Condition and update in phase \(r\)\\
\midrule
Turn & Wait for admission and local finish of \(r-1\) if applicable.
Compute from earlier installed data, erase and freeze the outbox.\\
Dispatch & Post each data entry separately.\\
Lock & After dispatch and receipt of all incoming data, lock the first
entries. Post a receipt to each peer separately.\\
Finish & Wait until all local receipts are posted and all incoming
receipts have arrived.\\
Final turn & After local finish of the last phase, release privately.
For common preparation, initialize local stock status instead.\\
\bottomrule
\end{tabularx}
\end{center}

Receipts serve only to enable the next action. They carry no
transferable evidence. Even padding can be rushed.

\subsection{An ordered schedule with fewer packets}\label{sec:ordered}

Alternatively use the ordering of~\cite[lines 308--518]{pw-v100}.
In phase \(r\), wait for the previous local lock and the current
data from lower indices. Compute the turn without using current
payloads and dispatch to higher indices. After those posts and
receipt of current data from higher indices, lock the inbox and
dispatch the held entries to lower indices. Finish those dispatches
before the next local turn. A final turn waits for the last lock
and final signals from lower indices, then posts a signal to each
higher index. Each dispatch may use separate activations.

\begin{lemma}[Installation]\label{lem:installation}
For either schedule, let \(I(r)\) be the instant immediately before
the first honest turn following phase \(r\), including a final turn.
Omit \(I(r)\) if no such turn occurs. At \(I(r)\) every
identity still honest has locked its phase \(r\) inbox. At every such
recipient, each sender still honest has its own actual entry installed.
For all other senders take the first winner separately at each recipient.
Under fair all-honest service both schedules finish. For \(R\) data
phases the receipt schedule uses \(2Rk(k-1)\) directed frames and
the ordered schedule \((2R+1)E\), where \(E=\binom{k}{2}\).
These counts exclude detached markers and extraneous traffic.
\end{lemma}
\begin{proof}
\emph{Receipts.} The actor holds its lock and all receipts. A
still-honest peer could post its receipt only after locking. With
honest service, induct through dispatch, lock and receipts. Each
ordered pair sends one data frame and one receipt per phase.

\emph{Ordered sends.} At a turn following \(r\), a lower survivor
has already sent upward in the new phase, or signalled at the end.
Either requires its phase \(r\) lock. A higher survivor sent downward
in \(r\) before the actor could lock, and only after locking itself.
The actor has its own lock. These implications use permanence of
takeovers. Honest service first enables turns in increasing order,
then locks in decreasing order, and finally terminal turns in
increasing order. Each edge carries two frames per phase and one
terminal signal.

In either case a sender still honest has always been honest, so
authentication gives the sender assertion. A departed sender's
earlier honest outbox need not win at any particular recipient.
\end{proof}

No external event intervenes between \(I(r)\) and its turn. The cut
does no private computation. An adapter retaining actual partial
queues, first winners and locks and showing only actual posts
preserves history and the normal functional by induction on actions.
Installed entries never change. No draw, report or erasure moves.

\subsection{Guards, echoes and split progress}\label{sec:guards}

A \emph{guard} sends \(\textsf{YES}\) after all required checks succeeded,
and \(\textsf{NO}\) otherwise, including the local status. Let \(H\) be the
parties honest at installation and \(H^+\) those with local success
and all installed entries \(\textsf{YES}\). The guard invariant is
\[
  H^+\ne\varnothing\quad\Longrightarrow\quad
  \text{every member of \(H\) passed the preceding checks}.
\]
Indeed a surviving sender's \(\textsf{NO}\) reaches every column by
Lemma~\ref{lem:installation}. A corrupt sender can still split \(H\).
Call an installation \emph{eligible} exactly when
\(H^+\ne\varnothing\). Then keep nominal records for all of \(H\). Only a still-honest clearer acts on them at its own turn.
A nonclearer retains its live work until its local negative turn,
then erases the affected stock or call work and latches failure.
It sends \(\textsf{NO}\) at every dependent guard, blocking all
clearance while it survives. Its departure can permit others to
proceed. An empty \(H^+\) leaves no dependent honest action.

To echo a public value, the speaker first sends it. In a fresh phase
each active party echoes its installed entry or an invalid code.
Accept only a complete identical valid vector agreeing with the local
entry. Two accepting survivors agree since each sees the other's
actual echo. A sole survivor uses its own view. The accepted value may
differ from a departed speaker's original outbox.

Outside the first three preparation phases, use a fresh phase for
each dependency, a processing phase for checks and erasures, and a
guard before dependent use. A check may send padding. The following
serial expansion uses public index order and the circuit's topological
order. Each arrow includes an installation with the requisite waits.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Operation & Successive phases\\
\midrule
Storage & Choose or derive cells \(\to\) offsets \(\to\) form tables
\(\to\) guard.\\
Echo & Speaker \(\to\) echoes \(\to\) check \(\to\) guard.\\
Affine proof & Echo value, then for each verifier and trial use
list \(\to\) sums \(\to\) side \(\to\) opening \(\to\) check \(\to\) guard.\\
Registration & Store main and auxiliary cells, then echo each
challenge and prove the response by an affine proof. End with a guard.\\
Call & Initial stock guard \(\to\) checked preprocessing \(\to\)
erasure \(\to\) input guard \(\to\) input echoes \(\to\) agreement
guard \(\to\) gates \(\to\) output guard \(\to\) output openings
\(\to\) final guard \(\to\) individual final turns.\\
\bottomrule
\end{tabularx}
\end{center}

Allocate the maximum branch lengths, pad skipped branches and reject
inconsistent public branch choices. Keep the distinguished guards
separate even with empty input, gate or output lists. An empty support
gets a direct check and placeholders. A challenge list must have
exactly one index per specified variable. A verifier reserves indices
on selection, the holder on accepting the list. Install the response
before drawing a challenge to it. In all exposure formulas a saved
message means the one fixed at its own turn, whether held or dispatched.

\section{Agreement and extraction with public questions}\label{sec:quantum}

The physical estimate bounds the mass of two events together. The
sites agree at every intersection, and the exterior guesses the
entire common word. Public questions are included in the exterior's
view. We first prove the estimate for arbitrary joint measurements and
then extract a short key from two independent linear maps.

We use the pairing and the event restriction rule of
Section~\ref{sec:form} throughout.

\subsection{A moment estimate for parallel squares}\label{sec:squares}

In each square the three row products are \(+1\) and the column
products are \(+1,+1,-1\). The two sites receive respectively a word
\(x\) of \(n\) independent uniform row choices and an independent word
\(y\) of \(n\) uniform column choices. A local answer gives all the
chosen lines. Complete invalid answers by fixed legal defaults.
For given questions write \(P_a,Q_b\) for the two POVMs. Only
cross-site commutation is imposed. A win means agreement at every
intersection. Write \(z\) for the word of intersection signs, encoding
\(-1\) by one, and \(W_z\) for the sum of \(P_a Q_b\) over winning
pairs with this word.

\begin{lemma}[Public-question guessing]\label{lem:square}
On the algebra generated by the sites,
\begin{equation}\label{eq:moment}
 \mathbb{E}_{x,y}\sum_z \mathcal K(W_z,W_z)\le 3\cdot 2^{-n/4096}.
\end{equation}
The joint probability of winning and guessing \(z\), with \(x,y\) public,
is at most \(2^{1-n/8192}\).
\end{lemma}
\begin{proof}
First take the terms with identical full answers in both arguments
of \(\mathcal K\). Denote their averaged winning sum by \(D\). For fixed \(x,a\)
let
\[
 u=P_a^{1/2}JP_a^{1/2}J\Omega,\qquad
 V=\mathbb{E}_y\sum_{b\ \mathrm{compatible\ with}\ (x,a,y)} Q_bJQ_bJ .
\]
The matched pairs form a subcollection of the products of two
commuting copies of a POVM, so \(0\le V\le1\).
We have \(D=\mathbb{E}_x\sum_a\langle u,Vu\rangle\) and
\(\mathbb{E}_x\sum_a\|u\|^2\le1\). Add any missing spectral mass at zero
and apply scalar Jensen to the cube. This gives
\(D^3\le\mathbb{E}_x\sum_a\langle u,V^3u\rangle\).

Expand the cube with three independent column words \(y_1,y_2,y_3\).
For the respective answers set \(T=Q_{b_1}Q_{b_2}Q_{b_3}\) in this
order. The summand is \(\mathcal K(P_aT,P_aT)\), which is nonnegative even
for non-self-adjoint \(T\). For fixed column words and answers, the
sum over compatible \(a\) is at most
\[
 \tfrac12\bigl(\omega(T^*T)+\omega(TT^*)\bigr)
\]
by~\eqref{eq:form}, cross-site commutation and \(\sum_aP_a^2\le1\).
This bound is independent of \(x\). It sums to at most one over
the three answers by summing the innermost squares in each product
successively.

Where the three column choices are distinct, their specified signs
cannot admit all three row choices. The product of the nine signs
would be both \(+1\) and \(-1\). If there are \(m\) such coordinates,
a compatible \(a\) can exist for at most a fraction \((2/3)^m\)
of the row words. We may now average over \(x\), since the preceding
bound for fixed answers no longer depends on it. Three independent
columns are distinct with probability \(2/9\), whence
\[
 D^3\le \bigl(1-(2/9)(1/3)\bigr)^n=(25/27)^n .
\]

For the other terms, the two sites and their \(J\)-copies give
nonnegative joint weights. Two row answers differing at more than
\(n/4096\) positions agree on the chosen intersections with probability
at most \(2^{-n/4096}\). Indeed distinct legal rows differ at two
signs, and summing away the column outcomes leaves a marginal
independent of \(y\). The same estimate applies to distant columns.

For near pairs use Cauchy--Schwarz in \(\mathcal K\) and the mean of the
diagonal weights. With \(u_0=1/4096\), a Hamming ball in either
answer alphabet has size at most
\[
 \sum_{j\le u_0n}\binom nj 3^j
 \le 2^{n(h_2(u_0)+u_0\log_2 3)}
 \le 2^{n/256},
\]
where \(h_2\) is binary entropy and \(h_2(u_0)\le u_0(12+2)\).
For \(a=u_0/(3(1-u_0))<1\), multiply the sum by
\(a^{u_0 n}\) and bound by \((1+3a)^n\). Also
\(-(1-u_0)\log_2(1-u_0)\le u_0\log_2 e<2u_0\). The joint count costs \(2^{n/128}\).
Since \((25/27)^{16}<1/2\), the near part, including the diagonal,
is at most \(2^{n/128-n/48}\). Adding the two distant parts
proves~\eqref{eq:moment}. Apply~\eqref{eq:guessform} and concavity of
the square root, using \(\sqrt3\le2\).
\end{proof}

\paragraph{Ideal realization.}
Use two maximally entangled qubit pairs per square. With \(X,Y,Z\)
the Pauli matrices, measure the chosen row of
\[
 \begin{pmatrix}
 X\otimes I & I\otimes X & X\otimes X\\
 I\otimes Z & Z\otimes I & Z\otimes Z\\
 X\otimes Z & Z\otimes X & Y\otimes Y
 \end{pmatrix}
\]
at the first site and the chosen column with each operator transposed
at the second. The operators on each line commute and have the
specified product. Matching observables on the two halves have equal
signs. This gives finite efficient ideal instruments.

\subsection{Two independent short images}\label{sec:images}

\begin{lemma}[Bilinear extraction]\label{lem:extract}
Let \(X\) range over binary \(s\times s\) matrices with exterior normal
substates \(\omega_X\) of total mass \(p\) and optimal guessing mass
\(G=\sup_{(F_X)}\sum_X\omega_X(F_X)\) over POVMs. Independently draw a
uniform binary \(B\times s\) matrix \(R\) and a uniform column
\(u\in\mathbb{F}_2^s\). For \(1\le r\le s\), the distance to \(B\) fresh bits
with \(R,u\) and the exterior retained satisfies
\begin{equation}\label{eq:extract}
 \tfrac12 \mathbb{E}_{R,u}\sum_z
 \left\|\sum_X(\mathbf{1}[RXu=z]-2^{-B})\omega_X\right\|_*
 \le \tfrac12\sqrt{p\,2^B\bigl(2^{2sr}G+2^{-r}p\bigr)} .
\end{equation}
\end{lemma}
\begin{proof}
Suppose \(p>0\) and normalize by \(p\) for this calculation. Use the standard form of the
exterior algebra \(N\) for the normalized total state. On
\(\overline{N\Omega}\) the form on \(a\Omega,b\Omega\) given by
\(\omega_X(a^*b)/p\) is bounded by domination and Cauchy--Schwarz.
Its positive operator \(P_X\) commutes with \(N\) by moving a left
multiplier between the arguments. These operators sum to the identity
there. Complete them off the subspace. Use \(\mathcal K\) on \(N'\). The
measurement \(JP_XJ\) in \(N\) gives
\[
 \sum_X \mathcal K(P_X,P_X)\le G/p,\qquad
 \sum_{X,Y}\mathcal K(P_X,P_Y)=1 .
\]
For each output \(z\) put
\(H_z=\sum_X(\mathbf{1}[RXu=z]-2^{-B})P_X\). Pairing with a self-adjoint
test contraction in \(N\) and applying~\eqref{eq:form} bounds the
normalized functional norm by \(\sqrt{\mathcal K(H_z,H_z)}\).

In \(\mathbb{E}_{R,u}\sum_z \mathcal K(H_z,H_z)\), the coefficient of \(\mathcal K(P_X,P_Y)\)
is
\[
  \Pr[R(X+Y)u=0]-2^{-B}
   =(1-2^{-B})2^{-\rank(X+Y)} .
\]
Indeed \(u\) lies in the kernel with probability
\(2^{-\rank(X+Y)}\). Otherwise \((X+Y)u\) has uniform image under
\(R\). For rank
at least \(r\), nonnegativity and total weight one give a contribution
at most \(2^{-r}\). For lower rank each \(X\) has at most \(2^{2sr}\)
neighbors by factoring the difference through \(r\) columns. Bound
each cross term by the mean of the two diagonal weights. This part
costs at most \(2^{2sr}G/p\). Cauchy--Schwarz over \(z,R,u\) and
restoration of \(p\) give~\eqref{eq:extract}. The case \(p=0\)
is immediate.
\end{proof}

\section{Helper retirement and the joint stock law}\label{sec:prep}

\subsection{Public capacities}\label{sec:capacity}

Fix the roster and its capacities before using any device. The
following choices apply to every name.
\begin{equation}\label{eq:base}
\begin{gathered}
 E=\binom{k}{2},\qquad m_0=3\lambda,\qquad \ell=16\lambda,\\
 D_0=k\lambda,\qquad s_1=\lambda+1,\qquad N=s_1^3 .
\end{gathered}
\end{equation}
For one name let \(I\) count input bits, \(O\) output occurrences and
\(a_0\) AND gates. Then \(L_0=ka_0\) counts local products and
\(B_0=k(k-1)a_0+EO\) counts checked correlations. Use the following
upper bounds, before choosing any physical word length,
\begin{equation}\label{eq:counts}
\begin{aligned}
 R_c&=I+O+(3+3D_0)L_0+\bigl(4N(4+k)+6\bigr)B_0,\\
 F_0&=kO+(3D_0+2)L_0+(4Nk+21N+12)B_0,\\
 R_{\mathrm{all}}&=(1+D_0)R_c,\qquad F_{\mathrm{all}}=(k-1)(F_0+D_0R_c),\\
 P_0&=8\ell(F_{\mathrm{all}}+1),\qquad T_0=2P_0(k-1)R_{\mathrm{all}},\\
 Q&=4NB_0+m_0T_0 .
\end{aligned}
\end{equation}
Here \(R_c\) counts global cells and \(F_0\) global affine openings
other than consistency responses. The local totals \(R_{\mathrm{all}}\)
and \(F_{\mathrm{all}}\) include auxiliary cells and per-verifier proofs.
The last two lines count pairs per cell, elementary tables and
raw records. Indeed each local product registers three main cells
and \(3D_0\) trial cells. Per correlation \(4N\) positions each
need four declarations and \(k\) tape cells, followed by at most
six new cells for the combined fields and copies. Tapes and tests use
at most \(4Nk+16N\) openings. The block and grid differences need
\[
 4s_1^2(s_1-1)+2s_1(s_1-1)\le5N .
\]
Of the twelve further openings, four suffice to check the aggregate
fields, two to use a gate record or open output coefficients, and
two to verify output copies. The remaining slack is unused.
Each global cell has \(D_0\) consistency responses and each proof
runs separately at the other \(k-1\) parties. Even if every proof
uses a given cell, \(\ell F_{\mathrm{all}}<P_0/8\).

For each public name \(a\) use its maximum circuit sizes in
\eqref{eq:counts}. Reserve \(Q_a\) positions per ordered pair,
allowing every allocation of owners. With maximum share width
\(w_{\max}\) choose
\begin{equation}\label{eq:allocation}
 Q_{\mathrm{total}}=k(k-1)\sum_a Q_a,\qquad
 B_{\mathrm{edge}}=\max\{1,2k(w_{\max}+1)Q_{\mathrm{total}}\}.
\end{equation}
Each raw position uses at most two share fields and two mask bits
per helper over the entire network. The choice of \(B_{\mathrm{edge}}\) covers even
charging all costs to each edge. Self fields use local coins.
The single invocation per site contains \((k-1)n\) squares. The
matrices, storage and traffic are polynomial in the stated public
resources. The constants make this an asymptotic construction.

Now set the physical parameters in order. Write \(D_*\) for the
factor multiplying \(32768\).
\begin{equation}\label{eq:sizes}
\begin{aligned}
 h&=\lambda+2k+4,\quad r=B_{\mathrm{edge}}+2h+6,\quad J_0=E(8h+32),\\
 D_*&=2r+E(B_{\mathrm{edge}}+1)+J_0+B_{\mathrm{edge}}+2h+10,\\
 s&=32768D_*,\quad n=s^2,\quad J_1=E(B_{\mathrm{edge}}+1)s .
\end{aligned}
\end{equation}
For example \(k=3,\ t=\lambda=I=O=1,\ a_0=0\) and one name give
\(B_{\mathrm{edge}}=2{,}670{,}119{,}987{,}328\) and
\(n\approx2.756\cdot10^{35}\). These are loose upper budgets.

\subsection{The three preparation messages}\label{sec:schedule}

The lower index on each edge asks rows and the higher asks columns.
Use \(n\) squares per edge in a single joint invocation at each site.
Partition the edge addresses by position, role, direction and owner
so that all intended uses are disjoint. Preparation reads no
application input.

\begin{enumerate}
\item \textbf{Questions.} At its first turn \(i\) draws independent
ternary questions for every peer, collects all answers at once and
retires the port. Use at most \(2h\) two-bit draws per letter, rejecting
\(11\) and using a fixed fallback on exhaustion. Complete answers to
legal lines. On each incident edge where \(i\) asks rows it draws an
independent uniform \(h\times n\) binary matrix \(M\). Send questions
and the respective row matrices. All these choices and the port call
ignore incoming fields and public events.

\item \textbf{Images.} From the installed first inbox form the local
intersection word \(z\) on each edge and reshape it as an \(s\times s\)
matrix \(X\). Each endpoint sends the tag \(Mz\) using the row
endpoint's matrix. That endpoint draws a uniform independent
\(B_{\mathrm{edge}}\times s\) matrix \(R\), computes \(RX\) and sends \(R\).
The column endpoint independently draws \(u\in\mathbb{F}_2^s\) uniformly,
computes \(Xu\) and sends \(u\). Retain only the local short image,
tags, status and public data. Erase the answers and words before
posting any of these messages.

\item \textbf{Retirement \(H_i\).} Read the installed second inbox.
Compare tags and compute each \(B_{\mathrm{edge}}\)-bit key using the local image
and the peer's map, as \((RX)u\) or \(R(Xu)\). In this same
transition form every helper bit and owner difference described in
Section~\ref{sec:helper}. Freeze the public outbox. Erase the images,
keys, helper records and their copies, retaining only the specified
owner workspace. This ends the early interval for \(i\). No packet
from this outbox need have left the site.
\end{enumerate}

\paragraph{Combination and stock guard.}
With the third inbox installed, each controller computes its owner
records and clears the workspace. Apply latched failures, erase bad
stock and send the stock guard in a separate phase. Denote this guard's
installation by \(K\) and the parties then honest by \(W\). The first
subsequent turn is a preparation-end turn independent of admission.

Use fixed lengths and total parsing throughout the three phases.
Every malformed required field latches failure. A failed tag or
parse check never suppresses a helper contribution. Always compute
the complete third outbox on decoded data. Only public-field validity
and tag equality are tested here. There is no key-dependent
acknowledgment. A failed party never uses its stock in an application.
An owner may retain its own end of an address under the rules below.
Its copy as a helper is gone.

\subsection{Raw records and multiplicative sharing}\label{sec:raw}

One position has distinct ordered owners \(S,T\) with fields
\((p,d)\) and \((v,\tau)\), respectively. The desired equation is
\(p+\tau=dv\). We first establish a weaker law at an eligible \(K\).
Relative to fixed analysis labels, public history and exterior state,
the free bits in Table~\ref{tab:raw} will have product law.
Section~\ref{sec:color} derives this law.

Use independent randomized linear sharings \(D,V\) of \(d,v\).
For every \(C\in\mathcal{A}\) its shares must have a law independent of the
secret. We require public binary bilinear forms \(f_i\) satisfying
\begin{equation}\label{eq:share}
  \sum_{i\in P} f_i(D_i,V_i)=dv .
\end{equation}

\paragraph{Thresholds.}
Take \(m=\lceil\log_2(k+1)\rceil\) and \(k\) distinct nonzero
points in \(\mathbb{F}_{2^m}\). Share a bit as the constant term of a random
polynomial of degree at most \(t\). At \(j\le t\) evaluation
points each prescribed view extends, with the fixed value at zero,
to exactly \((2^m)^{t-j}\) polynomials by interpolation. This includes
\(t=j=0\). The product polynomial has degree at most
\(2t<k\). Multiply each local product by its Lagrange weight at
zero and project onto the coefficient of \(1\) in a binary basis
containing \(1\). This gives~\eqref{eq:share}. Even trial division to
find a defining irreducible polynomial costs polynomial time in \(k\).

\paragraph{Listed families.}
Write \(A_1,\ldots,A_g\) for the maximal sets. Share each bit as the
sum of \(g\) otherwise uniform bits, giving component \(a\) to every
party outside \(A_a\). For each ordered pair \(a,b\), assign the
product of the first sharing's component \(a\) and the second's
component \(b\) to one party outside \(A_a\cup A_b\). Such a party
exists by~\eqref{eq:q2}. Each party sums its assigned terms.
Every forbidden set misses at least one component of each sharing.
The family \(\{\varnothing\}\) uses one maximal set.
In that case the single component is the bit itself. Conversely, if
two maximal sets cover \(P\), no party holds that component pair,
and the complement of either set is allowed by downward closure.
This is the entry partition used in Section~\ref{sec:cover}.

In both constructions, the fibers over shares seen by \(C\) have
equal size for either secret. Fix coordinates in the kernel of the
sharing constraints and vary just the secret. All shares are then
affine functions of it. In the polynomial case add the polynomial
of degree \(|C|\) obtained by normalizing
\(\prod_{i\in C}(z-z_i)\) to be one at zero, where \(z_i\) is
party \(i\)'s evaluation point. For a listed family flip one unseen
component. The translation is efficient even when previous messages
determined \(C\).

\subsection{One outgoing phase for all roles}\label{sec:helper}

At helper \(i\), reserve a share-sized field \(X_i\) and a mask bit
\(r_i\) jointly with \(S\), and a field \(Y_i\) and mask bit \(s_i\)
jointly with \(T\). These fields occupy different key addresses.
The symbol \(X_i\) here denotes a share field. For a self pair use
fresh independent coins copied into the two local roles. With
inconsistent keys each end uses its own copy, denoted by superscripts
\(\mathrm{h}\) for helper and \(\mathrm{o}\) for owner.

At \(H_i\) the helper addresses to \(T\) the bit
\[
 c_i=r_i^{\mathrm{h}}+s_i^{\mathrm{h}}+f_i(X_i^{\mathrm{h}},Y_i^{\mathrm{h}}).
\]
Independently at their own retirement turns \(S,T\) draw fair \(d,v\)
and their respective sharings \(D,V\). The owners send each other
the vectors
\[
 \alpha_i=D_i+X_i^{\mathrm{o}}\quad(S\text{ to }T),\qquad
 \beta_i=V_i+Y_i^{\mathrm{o}}\quad(T\text{ to }S).
\]
None of these messages depends on another third outbox. Include
self fields locally. For this position \(S\) retains only \(d,D\)
and \(\sum_i r_i^{\mathrm{o}}\), and \(T\) only \(v,(Y_i^{\mathrm{o}})_i\)
and \(\sum_i s_i^{\mathrm{o}}\). With hats for installed entries, combine as
\begin{equation}\label{eq:owners}
 \begin{aligned}
 p&=\sum_i\bigl(r_i^{\mathrm{o}}+ f_i(D_i,\widehat\beta_i)\bigr),\\
 \tau&=\sum_i\bigl(s_i^{\mathrm{o}}+\widehat c_i+
                   f_i(\widehat\alpha_i,Y_i^{\mathrm{o}})\bigr).
 \end{aligned}
\end{equation}
Clear the workspace. No test of a purported sharing is made.

For two surviving owners both difference vectors arrive faithfully.
Expanding~\eqref{eq:owners} by bilinearity and using~\eqref{eq:share}
gives
\begin{equation}\label{eq:offset}
 p+\tau+dv=\sum_i\bigl(r_i^{\mathrm{o}}+s_i^{\mathrm{o}}
             +\widehat c_i+f_i(X_i^{\mathrm{o}},Y_i^{\mathrm{o}})\bigr).
\end{equation}
On agreeing copies the contribution of \(i\) is \(c_i+\widehat c_i\).
This explains exactly how replacing an already visible helper bit
changes the record.

\subsection{Comparing the stock at an adaptive cut}\label{sec:color}

The simulator runs the actual instruments, images, retirement turns,
combinations and reports up to \(K\). If \(K\) is absent or ineligible,
it continues literally without using stock in an application. Otherwise
the next lemma permits a single change of distribution for all of \(W\),
before any projection onto the parties clearing the guard.

\begin{lemma}[Joint stock comparison]\label{lem:stock}
At eligible \(K\), replace the surviving raw records by fresh draws
from Table~\ref{tab:raw} with the labels specified below. The cost is
at most
\begin{equation}\label{eq:stock}
 \varepsilon_{\mathrm{stock}}=2En\,4^{-2h}+4\cdot 3^k E\,2^{-h}.
\end{equation}
The bound covers a takeover after one endpoint's \(H_i\) and before
the other endpoint has erased its image.
\end{lemma}

\begin{proof}
\textbf{Step 1. Selected edge laws.}
Couple ternary sampling to unlimited independent draws. There are
\(2En\) letters, each exhausting with probability \(4^{-2h}\).
We account for their exceptional mass at the end. For analysis
partition the parties at \(K\) by three colors,
\[
\begin{aligned}
 C_{\mathrm{early}}&=\{i:\text{taken over before an honest }H_i\},\\
 L&=\{i:\text{honest }H_i\text{ followed by takeover before }K\},\\
 W&=\{i:\text{still honest at }K\},\qquad G=L\cup W .
\end{aligned}
\]
At most \(3^k\) partitions occur. Each selects a subnormalized
experiment. Since \(I(2)\) precedes the first honest \(H_i\),
all of \(G\) were honest at both installations and thus
received each other's true first and second fields. Every edge in
\(G\) touching \(W\) passed the tag check at its \(W\) endpoint.
This holds even if its other endpoint erased on rejection of a
different peer. All of \(G\) computed their helper contributions.

For a fixed partition compare the selected actual process to the
selected part of an auxiliary process. In the latter, for each edge
inside \(G\) touching \(W\), use one independent common uniform
\(B_{\mathrm{edge}}\)-bit word at both retirement operations in place of the keys.
Keep both tag comparisons and use actual keys elsewhere. Select the
partition and eligibility in each process on its own history. A path
may be discarded at the first incompatible event. The selected
auxiliary pieces for different partitions need not sum to mass one.

Change one edge at a time. On the piece under comparison discard a
takeover of either endpoint before its own \(H_i\), stopping before
the report, since it would belong to \(C_{\mathrm{early}}\). The actual simulator
answers all such requests literally. A takeover after \(H_i\) must
be answered even before the peer retires. Its remaining workspace
and outbox use only the key, public data and other randomness.
They require no discarded image.

\emph{Unequal words.}
The mass of different intersection words with equal tags is at most
\(2^{-h}\). The row matrix is independent of both honest question
words and the answers in the unrestricted experiment. Even if the
row endpoint posts the matrix before column collection, the column
call ignores that post. Dropping schedule restrictions and summing
remote instruments gives this experiment by the bimodule identities.
For any nonzero difference, each independent matrix row annihilates
it with probability \(1/2\). Each side of the comparison has the same
exceptional mass bound, so this part costs at most \(2^{-h}\) in
half norm.

\emph{Equal words.}
Compare at the first installation \(I(1)\), before publication of any
second-phase message. Both target ports have retired. On the selected
piece privately compute the tags and the nontarget images and maps of
the two endpoints from their fixed first inboxes. Publish nothing
ahead of schedule. The target choices \(R,u\) are independent and
can be deferred. Omit the target images. Only the public choices
and common key are needed later, since any request inspecting a
target image before its erasure leaves this piece. This reasoning
applies separately to the two endpoints.

For the common word on the equal-word mass, the exterior enlarged
by these short data has guessing mass at most
\begin{equation}\label{eq:leak}
 G_{\mathrm{guess}}\le 2^{J_0+J_1+1-n/8192}.
\end{equation}
To prove it, fix the two sites' independent nontarget questions and
independent public coins. Coarse-grain each site's joint measurement
to its answer on the target edge. Lemma~\ref{lem:square} allows both
target questions to be public. Sum over possible guesses for all
other answer-dependent disclosures of those two sites. They have \(2(k-1)\)
incidences. Two tags
per incidence and at most eight local parse and status bits per
incidence fit in \(J_0\), since \(2(k-1)\le2E\). Here it suffices
to retain one validity bit per question word, matrix, answer word,
tag and image map and one failure latch. The original public fields
already determine all public parsing. There are at most
\(2(k-2)\le E\) nontarget incidences.
Each image uses at most \(B_{\mathrm{edge}}s\) bits, within \(J_1\)
in total. Questions and public matrices are independent coins or
exterior messages.

For each fixed list of guesses and target question pair, the
scheduler, other-site measurements and adaptive controls, prior
auxiliary changes, permitted reports and final guessing measurement
pull back to a sub-POVM on the exterior. Stop before a forbidden
endpoint report and complete by a default guess. Drop the list
agreement and all restrictions except the target win and guess.
This increases positive mass outcome by outcome, since the coarse
effects are sums of positive effects commuting with the exterior
tests. Summing over the lists gives~\eqref{eq:leak}. In particular
this argument never fixes other sites' answers as independent data
or guesses a private exterior state.

This is the joint win-and-guess bound from Lemma~\ref{lem:square},
without conditioning on agreement. By~\eqref{eq:sizes},
\(n/8192=4sD_*\). Since \(s\ge r\) and
\(D_*\ge 2r+E(B_{\mathrm{edge}}+1)+J_0+1\), we have
\begin{equation}\label{eq:margin}
\begin{gathered}
 2sr+J_0+J_1+1-n/8192\le-r,\\
 \tfrac12\sqrt{2^{B_{\mathrm{edge}}}\,2\,2^{-r}}=2^{-h-7/2}\le2^{-h}.
\end{gathered}
\end{equation}
Apply Lemma~\ref{lem:extract} with \(B=B_{\mathrm{edge}}\) and
\(0\le p\le1\), keeping both seeds. The common
continuation reveals \(R,u\) in the actual order and permits adaptive
losses after either disclosure. The other short images suffice for
late choices by corrupt peers. Applying this continuation and the
selection rules costs no extra distance. Including unequal words,
each changed edge costs at most \(2\cdot2^{-h}\).

This comparison extends to the public controls, remaining records,
key values actually used and the owner and helper coins needed below.
It excludes raw words and image explanations of changed keys.

\medskip
\noindent\phantomsection\textbf{Step 2. Equal-weight fibers.}\label{sec:fibers}
In the auxiliary law use the following table also after exposing
either owner. A mixed row states the general affine law. Its last
column specializes it when the missing side has just been fixed.
\begin{center}
\small
\refstepcounter{table}\label{tab:raw}%
\textbf{Table \thetable.} Raw records at the stock cut. Free bits are
independent and uniform across positions.\par\smallskip
\begin{tabularx}{\linewidth}{@{}l l l Y@{}}
\toprule
Survivors & Free & Relation & Restriction of the first row\\
\midrule
\(S,T\) & \(p,d,v\) & \(\tau=p+dv+\xi\) & All copies and deliveries faithful imply \(\xi=0\).\\
\(S\) only & \(d\) & \(p=w+jd\) & Expose \(T\). Then \(p=(\tau+\xi)+vd\).\\
\(T\) only & \(v\) & \(\tau=a+bv\) & Expose \(S\). Then \(\tau=(p+\xi)+dv\).\\
Neither & None & Unrestricted & No refresh.\\
\bottomrule
\end{tabularx}
\end{center}
For fixed \(v,\tau\) in the first row there is exactly one \(p\)
per \(d\), and for fixed \(p,d\) exactly one \(\tau\) per \(v\).
Thus each indicated remaining bit is fair. We now justify the rows
at the cut, where the missing owner might never have followed the
protocol.

Fix an auxiliary piece. Hold fixed the visible path, all reports,
the original and installed public messages, the data on edges to \(C_{\mathrm{early}}\)
and the additional opposite-side information specified in each case.
This may refine by unseen data incident to early losses. An exposure
in \(L\) leaves its spent helper copies on an edge to \(W\) free.
The following bijections preserve the controls that selected this path.

\emph{Both owners survive.}
At helpers in \(C_{\mathrm{early}}\) the fixed \(X_i,Y_i\) and public differences
specify \(D_{C_{\mathrm{early}}},V_{C_{\mathrm{early}}}\). Apply the translations in Section~\ref{sec:raw}
to change either secret. For \(i\in G\), reset both copies to
\(X_i=\alpha_i+D_i\) and \(Y_i=\beta_i+V_i\).
Before imposing the public constraints these are independent uniform
address fields or self fields. Preserve each original \(c_i\) by
taking
\[
 s_i=c_i+r_i+f_i(X_i,Y_i).
\]
The right side of~\eqref{eq:offset} is fixed, consisting of fixed
terms at \(C_{\mathrm{early}}\) and the public discrepancies \(c_i+\widehat c_i\)
at \(G\). Denote it by \(\xi\). For every \(d,v\), one \(r_i\) in
\(G\) with the matching change to \(s_i\) realizes either desired
\(p\). Fix all other \(r_i\) there. The three free bits are therefore
independent fair. No helper in \(L\) revealed those fields and the
changed owner copies reside only at \(W\).

\emph{One surviving owner.}
Fix the complementary sharing coordinates and the shares at
\(C_{\mathrm{early}}\). For \(S\) alone keep the \(T\)-side data,
in particular \(Y_i,s_i\) at the honest helper operations and the
arbitrary installed \(\widehat\beta\). For each \(d\) reset
\(X_i=\alpha_i+D_i\) throughout \(G\) and solve uniquely for
\(r_i=c_i+s_i+f_i(X_i,Y_i)\). For \(T\) alone keep the \(S\)-side
data, \(X_i,r_i\) at those operations and every installed
\(\widehat\alpha,\widehat c_i\). For each \(v\) reset
\(Y_i=\beta_i+V_i\) throughout \(G\) and solve uniquely for
\(s_i=c_i+r_i+f_i(X_i,Y_i)\).
Each substitution changes both copies on the relevant edges, or
the two local roles at a self address. If a departed owner in \(L\)
was also a helper, only its erased data for the other owner change.
Its own retained owner work stays fixed.

The two choices have equal weight in each case. By bilinearity,
\eqref{eq:owners} gives respectively \(w,w+j\) for \(d=0,1\) and
\(a,a+b\) for \(v=0,1\). Keep the kernel coordinates as labels.
For example, with no early loss one may fix the nonconstant
polynomial coefficients. Averaging over them can mix different
affine rules. With neither owner surviving there is nothing to draw.

The changes above fix true public outboxes as well as replacements,
validity tests, waiting and installed frames, reports of all other
roles and the colors. They act independently across disjoint
addresses. Use fixed linear bases for complementary coordinates.
The old free bits invert the changes. The exterior applies exactly
the same sequence of normal operations on the resulting histories.
Summing equal-weight refinements proves Table~\ref{tab:raw} jointly
on each auxiliary piece.

\emph{Returning to the actual experiment.}
The simulator knows which \(H_i\) occurred honestly. Its private
generation records yield \(\xi\) by~\eqref{eq:offset}, or the mixed
coefficients by the two evaluations above. For example, with \(S\)
alone, each \(i\in G\) was simulated at \(H_i\), and the terms at
\(C_{\mathrm{early}}\) need only \(S\)'s local data. No unobserved corrupt coin is
required. If a required equality of copies fails on the actual path,
use fixed fallback labels, say zero. Such equalities always hold
where used on the auxiliary piece.

Write \(\mu,\nu\) for the actual and auxiliary substates of one
color at \(K\). Let \(P_1\) discard scratch and \(P_2\) refresh
the table before discarding scratch. Keep the same labels, public
controls, reports, fixed opposite data and exterior in both
projections. Discard all scratch identifying a replaced free bit.
The preceding bijections give \(P_1\nu=P_2\nu\), so
\[
\begin{aligned}
 \dist(P_1\mu,P_2\mu)
 &\le \dist(P_1\mu,P_1\nu)+\dist(P_2\nu,P_2\mu)\\
 &\le 2\dist(\mu,\nu).
\end{aligned}
\]
There are at most \(E\) edge changes per color. Summing gives
\(4\cdot3^k E2^{-h}\). For the initial coupling preassign independent
success indicators to all \(2En\) slots, including unused ones.
The accepted letter is uniform independently of its rejection count.
Restrict both projections to the common nonexhausted mass. They agree up to \(K\)
on exhaustion, so the remaining two parts together cost at most
\(2En\,4^{-2h}\). This proves~\eqref{eq:stock}. Neither conditioning
a quantum state on a history nor enumerating the colors is a simulator
operation.
\end{proof}

\section{From shared stock to a named call}\label{sec:allocator}

Reserve disjoint slices of raw records per ordered owner pair and
public name, including the checks of Section~\ref{sec:checked}.
Only capacities need be known at preparation. On admission, take
the necessary positions in canonical order for the chosen circuit.
Use a slice at most once, never consult another call's positions,
and erase leftover addresses when no longer needed. A takeover
includes all unused records at that site.

Start locally only after the preparation-end turn and admission
notice. The initial call guard requires usable stock. A party without
it follows the inactive schedule. The split rule of
Section~\ref{sec:guards} applies also at preparation end. Before a
negative turn the full record is live. Afterwards the simulator
keeps only the nominal opposite sides for that work. A loss fixes the indicated
side of each position in Table~\ref{tab:raw} separately. The remaining
free bits retain product law relative to the updated labels, even
when past outputs determine the next slice.

\subsection{Assignments and reports}\label{sec:assignment}

After the stock comparison the simulator runs all input-independent
preprocessing literally. An \emph{assignment at a verifier} is an
analysis label recovered from this generation record. A real verifier
constructs lookup tables and checks received openings. It need never
compute a majority of hidden choices. Reports omit analysis labels.

Fix the effective choice using the offset actually installed at that
verifier, before any dependent challenge. Retain separately the honest
holder's own outbox. A later replacement may differ. A verifier
takeover demands its actual state, while the simulator keeps the
original holder lookup for future reports. No takeover report contains
a private draw from an unperformed turn.

\section{One-use authentication with offsets}\label{sec:auth}

A changed helper contribution can leave an offset even between honest
owners. A resulting honest rejection must be simulated with its
correct joint law. We first keep track of which entry a holder can
open and then use fresh pairs of such entries to check affine claims.

\subsection{An elementary bit}\label{sec:bit}

A holder \(U\) stores a bit \(x\) for a distinct verifier \(V\)
using \(m_0\) independent records oriented \(S=V,T=U\), with
\(m_0\) as in~\eqref{eq:base}.
For each, \(U\) sends \(e=x+v\), retains \(\tau\) and erases
the separate \(v\). After installation \(V\) uses \(\widehat e\)
to form
\begin{equation}\label{eq:lookup}
 L_j=p+(j+\widehat e)d,\qquad j\in\{0,1\}.
\end{equation}
Erase the raw verifier fields after table formation. One opening
sends \(x\) and all \(m_0\) tags. Require agreement with every
entry for \(x\), then burn the tables.

With two surviving owners \(\widehat e=e\). For fixed \(x\) the
inverse of \((p,d,v)\mapsto(e,L_0,L_1)\) is
\[
 v=e+x,\qquad d=L_0+L_1,\qquad p=L_0+ed .
\]
Thus the three images are independent fair bits. The holder's
tag is \(L_x+\xi\). Given its original side, any installed
\(\widehat e\) selects \(v+\widehat e\), with entry \(\tau+\xi\)
and an independently fair opposite entry by Table~\ref{tab:raw}.
The verifier makes no correction.

For a corrupt holder and honest verifier, \(p=w+jd\) gives choice
\(j+\widehat e\), entry \(w\) and a fresh opposite entry. For a lost
verifier and honest holder, the holder lookup is \(a+b(x+e)\) using
the original \(e\). Thus the simulator retains both possible tags
even if the verifier stores no table. On a new loss use the shifted
restriction in Table~\ref{tab:raw} and keep the holder function
separate from the actual verifier table.

Assign a bit at each still honest verifier by majority of the
\(m_0\) effective choices at storage, breaking ties to zero. An
opening against this assignment requires guessing at least
\(\lceil m_0/2\rceil\) independent unused entries. Before the
first attempt these have affected no report, check or message. For
an owner that changes hands one can fix even the entire original
receiver side. Stop observing a verifier on its corruption. A wrong
accepted bit thus has mass at most \(2^{-\lceil m_0/2\rceil}\).
An offset can cause extra rejections without reducing this number
of hidden entries.

\subsection{Affine claims and partial openings}\label{sec:affine}

For each local cell \(x\), store \(P_0\) independent pairs
\((r,r+x)\) with fresh fair \(r\), separately per verifier. Tag
both bits by Section~\ref{sec:bit}. At completed storage assign the
cell by majority of the assigned pair sums, ties zero. Use the
counts in~\eqref{eq:base} and~\eqref{eq:counts}. Echo the affine claim, remove its
public constant and cancel repeated variables. Check an empty
support directly. For each distinct verifier perform \(\ell\) trials
with the same public expression.

\begin{enumerate}
\item The verifier independently selects a uniform unspent index
for each included variable. Draw in the next power-of-two range
with at most \(2\lambda\) attempts, failing on exhaustion. Check
the list and reserve the pairs irrevocably at the respective local
events in Section~\ref{sec:guards}.
\item The owner sends the two side sums. Require their XOR to
equal the claimed variable sum. Install them before drawing the
challenge.
\item The verifier draws a fresh fair bit selecting a common side
for all variables. Open that side with tags and check its sum.
Burn both sides at the holder's opening turn and the verifier's
checking turn, or on local failure. There is no second attempt.
\end{enumerate}

Fewer than \(P_0/8\) pairs per cell can be spent. Among the remainder
the fraction \(f_i\) disagreeing with the cell assignment is at most
\((P_0/2)/(7P_0/8)=4/7\). Independence of the fresh draws gives
the probability of the assigned XOR by multiplying the expectations
of the disagreement signs,
\[
 \tfrac12\left(1+\prod_i(1-2f_i)\right)\ge3/7 .
\]
A negative product has a negative factor of magnitude at most \(1/7\).
Whenever the pair sums give the assigned XOR, a false claim admits
at most one passing side outside elementary failures. Successive prefix bounds give
\((1-(3/7)/2)^\ell=(11/14)^\ell\) per false local proof at a
surviving verifier. Refusal and loss of that verifier only remove
mass. The prover may change hands during a trial.

\begin{lemma}[Partial openings]\label{lem:opening}
For a true affine claim of an honest holder fix its reduced variable
sum and the lookup functions. For nonempty support of size \(d\)
let \(x\) be the cell vector and \(l,l+x\) the split vectors.
At any interruption use the following law.
\begin{description}
\item[No sums frozen.] The left bits are independent fair.
\item[Sums frozen.] The two parities are uniform subject to their
prescribed XOR. Given only these sums, choose \(d-1\) left bits
freely and force the last to give the saved left parity.
\item[Side frozen.] Keep that vector and its actual tags, even in a
held outbox. Its mate is its translate by \(x\).
\item[Local burn.] Exclude the burned private fields from the report.
Keep actual public records. No reservation becomes available again.
\end{description}
Empty support uses a direct constant check and no parity draw.
\end{lemma}
\begin{proof}
Each parity class has \(2^{d-1}\) elements, also for \(d=1\).
Translation by \(x\) bijects the two classes. Given the sums, the
verifier's state and a side chosen from them, this bijection is
unchanged. The chosen vector determines its tags through the
original holder functions. With honest tables a mismatch depends
only on the shifts. To vary \(x\) at fixed parity preserve the
chosen vector, or the left vector if only sums are frozen, and
translate its mate. This is invertible even for a side chosen by a
lost verifier. A burn projects the resulting law onto the remaining
fields. Disjoint pairs give the same argument successively at
adaptive reservations.
\end{proof}

\subsection{Common assignments across verifiers}\label{sec:common}

For a global cell \(x\), locally store \(x\) and \(D_0\)
fresh auxiliary cells \(y_{jh}\), one per party \(j\) and repetition
\(h\le\lambda\). An honest owner uses the same masks for all verifiers
with separate splits. Finish all offsets, table formation and the
guard before challenges. Each \(j\) echoes \(\lambda\) fresh bits
\(c_{jh}\). For each, the owner echoes \(z_{jh}=y_{jh}+c_{jh}x\)
and proves this affine value at every verifier. Auxiliary cells
are local and require no recursive registration. Later global
openings likewise use one echo and separate proofs with identical
coefficients.

If two surviving verifiers assign different \(x\), a common correct
response forces \(c_{jh}\) to equal the XOR of their assigned
\(y_{jh}\)'s. These assignments precede the challenges. Use the
\(\lambda\) challenges of the first verifier and sum over pairs.
The error per global cell outside earlier failures is at most
\(k^2 2^{-\lambda}\). An owner still honest at successful storage
has its actual assignment at every surviving verifier. One verifier
suffices for a corrupt owner. A sole surviving owner uses its own
value. The common assignment persists as the set shrinks.

For an honest owner changing \(x\) by \(\Delta\) translate each
\(y_{jh}\) by \(c_{jh}\Delta\) to preserve \(z_{jh}\).
Lemma~\ref{lem:opening} preserves the proof at each verifier.
These auxiliary masks are used only once.

\section{Checked preprocessing and erasure}\label{sec:checked}

Register one independent fair input mask \(r\) at its owner per
input bit, irrespective of fanout. Register one independent fair
mask \(\rho\) at the recipient of each output occurrence. Use new
material for every product and every occurrence. All openings below
are global affine openings with guards.

\subsection{Local products}\label{sec:local}

For each AND gate and party, register independent fair \(a,b\)
and \(f=ab\) at that party. In \(D_0\) trials register fresh
\(u,w,g=uw\) before the respective fresh echoed challenge. Cycle
through all challengers \(\lambda\) times. On zero open the trial
and check \(g=uw\). On one open \(A=a+u,\ B=b+w\), then prove
\[
  f+g+Bu+Aw+AB=0 .
\]
The left side is \(f+g+ab+uw\). At a surviving verifier with a
false main triple, at most one challenge can pass for each fixed
trial triple. Its own \(\lambda\) challenges therefore give cost
at most \(2^{-\lambda}\), hence \(k2^{-\lambda}\) per main triple.
A surviving owner uses its actual triple. For honest generation keep
zero trials fixed and in each one trial put \(u=A+a,\ w=B+b,\ g=uw\)
under a change of \(a,b\). These equal-weight substitutions leave
the main pair free.

\subsection{Cross products and output edges}\label{sec:blocks}

For each AND gate prepare a checked correlation per ordered pair of
distinct parties. For each output occurrence prepare one per unordered
pair in index orientation. Allocate \(4N\) disjoint raw records of
that orientation per correlation, using~\eqref{eq:base}. Both owners globally register their two fields
as declarations. Register an independent \(4N\)-bit tape at every
party. Finish \emph{all} these registrations before opening any tape.
Open the tapes and XOR them. For every one flag, open all four fields
and check \(p+\tau=dv\). Require at least \(N\) untested positions
and retain the first \(N\) in public order. In an honest execution
the \(4N\) flags are independent fair bits. Hoeffding's
inequality~\cite{hoeffding} for a drop by \(N\) from the mean
\(2N\) bounds shortage by \(\exp(-2N^2/(4N))=\exp(-N/2)\).

\paragraph{False equations.}
Fix a witness \(J\) honest through acceptance. Use its own fields
for cells it owns and its assignments for the others. The other
tapes are fixed at \(J\) before its uniform tape is revealed. Its
registration traffic has the value-independent law of
Section~\ref{sec:auth}. Hence missing at least \(\lambda\) fixed
false equations has mass at most \(2^{-\lambda}\) per witness.
This also applies with both owners corrupt. Throughout, charge an
opening that violates an assignment to the earlier soundness
estimates, and drop later exits when bounding success.

\paragraph{Defects of the opposite declaration.}
Correctness of a particular equation does not guarantee that the
surviving choice remains hidden. Fix one surviving owner as witness
and the original opposite side, even if that party is honest now
and leaves later.
Table~\ref{tab:raw} gives both comparisons. At \(T\) compare
the assigned sender pair with \((a,b)\), equal to \((p+\xi,d)\)
after exposure. At \(S\) compare the assigned receiver pair with
\((j,w)\), equal to \((v,\tau+\xi)\) after exposure.
A difference is a \emph{defect}. A nonzero binary affine difference
has at most one root, so each defective declaration fails on at
least one of the two free choices. Even a faithful declaration in
a two-owner record can be defective when \(\xi=1\).
Conversely a true equation at the sampled bit can hide a defect.
For example at \(T\) a changed slope with unchanged intercept
passes when \(v=0\).

The free choices stay independent through registration. Fix the
opposite data, verifier tables for the surviving owner's declarations
and earlier reports. The offsets \(e\) are fair, and the proof
translations of Section~\ref{sec:auth} preserve every public prefix
on varying these choices. Checks of other owners use separate
positions. Consequently their actions, reports and assignments can
be fixed without fixing the surviving choices. The witness's tape
is independent of these choices and hidden until opening. With
other declarations and tapes fixed, each defect is independently
selected and detected with probability at least \(1/4\) if tests
are continued without selective exits. Thus passing with at least
\(\lambda\) defects has mass at most \((3/4)^\lambda\) per surviving
owner. Both estimates concern joint success events at named
witnesses. They require no advance conditioning on the final set.

\paragraph{Checking blocks.}
Arrange the \(N\) retained positions in an \(s_1\times s_1\) grid of
blocks, each of length \(s_1\). In each block compare every other
index \(i\) with anchor 0. Open the first line before the second
so that the latter coefficients are public.
\begin{equation}\label{eq:block}
\begin{aligned}
 D_i&=d_0+d_i, & G_i&=v_0+v_i,\\
 P_i&=p_0+p_i+G_i d_0, & Q_i&=\tau_0+\tau_i+D_i v_i .
\end{aligned}
\end{equation}
Require \(P_i=Q_i\). Indeed \(P_i+Q_i\) equals
\((p_0+\tau_0+d_0v_0)+(p_i+\tau_i+d_iv_i)\).
Outside the first charged event fewer than \(\lambda\) false
equations remain at a successful witness. Each block of
\(\lambda+1\) therefore contains a correct equation. All errors
within a passing block are equal, so all vanish. Keep the anchors
and compress them as follows.

\paragraph{Hidden coordinates after compression.}
With both owners surviving, every retained \(\xi\) is now zero.
For a fixed anchor the inverse to the nonanchor disclosures is
\[
 d_i=d_0+D_i,\qquad v_i=v_0+G_i,\qquad p_i=p_0+P_i+G_i d_0 .
\]
Then \(\tau_i=p_i+d_iv_i\) and \(Q_i\) duplicates \(P_i\).
Thus the anchor triples remain independent fair. With one owner surviving, mark and fix each
block containing a defect. Fewer than \(\lambda\) blocks are marked.
In a clean block at \(T\) the assigned sender data are fixed. The
\(G_i\) fix only differences and \(Q_i\) duplicates \(P_i\). At
\(S\) the assigned receiver data are fixed, the \(D_i\) fix only
differences and \(P_i\) duplicates \(Q_i\). The checked equality
then holds for either base since the opposite affine rule is exact.
Each such block leaves a free base. Each mark spoils at most one
row and one column, leaving a clean row for \(S\) and a clean
column for \(T\).

\subsection{A rectangular array identity}\label{sec:grid}

Index the rows and columns of an array from zero. In the indicated
order, \(S\) opens all row differences \(D_{ij}=d_{ij}+d_{i0}\)
and \(T\) all column differences \(G_{ij}=v_{ij}+v_{0j}\).
Check both sets of differences by global openings.
The zero entries on the axes are implicit. Set
\begin{equation}\label{eq:grid}
\begin{aligned}
 d&=\sum_i d_{i0}, & v&=\sum_j v_{0j},\\
 p&=\sum_{i,j}(p_{ij}+G_{ij}d_{ij}+D_{ij}G_{ij}), &
 \tau&=\sum_{i,j}(\tau_{ij}+D_{ij}v_{ij}).
\end{aligned}
\end{equation}
Expanding \((d_{ij}+D_{ij})(v_{ij}+G_{ij})=d_{i0}v_{0j}\)
shows that the combined error \(p+\tau+dv\) is the sum of the
component errors. With all triples free, fixing the differences
leaves independent row and column bases. One free \(p_{ij}\) makes
the aggregate \(p\) uniform given the bases.

If only \(S\) survives, one row of independent free \(d_{ij}\) with
\(p_{ij}\) affine in its own slope suffices. Fix the other rows.
Row differences leave one free base, and for any fixed \(G\) the
combined \(p\) is affine in the free \(d\). If only \(T\) survives
use one column of free \(v_{ij}\) with affine \(\tau_{ij}\), holding
the other columns fixed. The opposite differences are fixed by the
opposite declarations on a successful checked path.

The combined equation thus holds at every surviving witness.
The assigned opposite aggregate determines the mixed affine rule.
With neither owner surviving only this assigned equality is needed.

For a gate register the four combined fields anew and prove their
differences from the local affine expressions equal to zero.
For an output edge do likewise, then open \(d,v\) globally.
Register and verify the copies
\[
  \zeta=p\quad\text{at }S,\qquad \zeta=\tau+dv\quad\text{at }T .
\]
The opened coefficient makes these checks affine. The copies agree.
The common bit is free with two survivors and fixed by the opposite
assignment on a mixed edge.

\subsection{The cut before input masking}\label{sec:joint}

\begin{lemma}[Joint law at the input guard]\label{lem:joint}
Before the input guard erase this call's auxiliary masks, trial
triples, raw positions, tapes, intermediate records, spent splits,
temporary openings and unused pad material. Retain original inputs,
masks, main triples, compressed gate records, output copies and the
unspent splits, selected tags and verifier tables for these cells.
Keep public state and addressing.

At an eligible input guard take \emph{all} parties still honest
before projecting to those clearing it. Impose the good-success
restrictions only at witnesses surviving this cut. Fix lost owners'
assignments, public controls, and unspent verifier and original
holder lookup \emph{functions}. Fixing a function leaves the selected
entry unspecified. Relative to these labels the joint law is as follows.
\begin{enumerate}
\item Input and output masks and all local main pairs \(a,b\) are
independent fair, with \(f=ab\).
\item Each compressed gate record follows Table~\ref{tab:raw} with
\(\xi=0\) and the assigned opposite fields for a mixed pair.
\item Each two-survivor \(\zeta\) is independently fair. A mixed
\(\zeta\) equals the assigned opposite copy.
\item Given the cells, each unspent left split is independently
fair, its mate is its sum with the cell and the tags use the holder
lookups.
\end{enumerate}
\end{lemma}
\begin{proof}
Refine a reached path by fixed opposite sides, tested entries,
tapes, marked blocks and nonpivot coordinates. Use the restrictions
on assignments, equations and defects only at witnesses surviving
this cut. Changing the free coordinates above preserves these
restrictions. Unmarked mixed positions keep their valid equations.
Two-survivor retained blocks have zero errors.

Keep opened output slopes and choices. Recompute compression and
use the substitutions of Section~\ref{sec:local}. Translate the
consistency masks as in Section~\ref{sec:common}. Apply
Lemma~\ref{lem:opening} to every affected proof, with fresh left
coordinates for unspent splits. For a new elementary bit \(x'\)
set \(v'=e+x'\) at the original offset, and use the holder lookup
at \(x'\). This inverts~\eqref{eq:lookup} with the verifier's actual
table fixed. All old opened tags, reports of lost parties,
checks affecting the path and exterior controls are unchanged.
Fix extra coordinates in bases of the relevant kernels. These are
invertible changes on disjoint coins of equal weight. Corresponding
classical histories induce identical exterior normal blocks.

An earlier false acceptance may be charged even if its verifier later
leaves. The resampling itself imposes no restriction on such a
departed verifier's unobserved errors. Input-free generation lets
the simulator check the needed restrictions at the current cut.
On a bad success use the exceptional rule in Section~\ref{sec:one}.
With no eligible cut retain literal records for failures and reports.
The equal-weight refinements sum to the claimed joint law without
a union over histories.
\end{proof}

\section{Online computation and adaptive reports}\label{sec:online}

\subsection{Circuit messages and correctness}\label{sec:wires}

Echo \(E_x=x+r\) for each input. After accepted echoes and the
agreement guard, place \(E_x+r\) at its owner and zero elsewhere.
Place constants at party 1. Store each wire share as an affine
expression in that party's cells with public coefficients. XOR adds
the expressions. For corrupt owners use assigned cells to define
their nominal shares.

For an AND with input sharings \(\sum_i x_i,\sum_j y_j\), process all
ordered terms in public order using fresh material. Every following
disclosure is a global checked opening.
\begin{itemize}
\item For \(x_i y_i\), open \(A=x_i+a\), then \(B=y_i+b\).
Add \(f+Ba+Ab+AB\) at \(i\).
\item For \(x_i y_j\) with \(i\ne j\), take \(S=i,T=j\).
Open \(A=x_i+d\), then \(B=y_j+v\). Add the respective contributions
\begin{equation}\label{eq:cross}
   p+Bd+AB\quad\text{at }i,\qquad \tau+Av\quad\text{at }j .
\end{equation}
\end{itemize}
The local term equals \((a+A)(b+B)\).
The pair in~\eqref{eq:cross} sums to \((d+A)(v+B)\) since
\(p+\tau=dv\). Thus on the enforced assignments each new sharing
sums to the correct wire value, by induction from the input echoes.
Each claim must pass its proofs and a guard before dependent use.
This includes contributions from deviating owners.

For each output occurrence with recipient \(R_0\) and shares \(w_i\),
globally open, in party order,
\begin{equation}\label{eq:output}
  Z_i=w_i+\sum_{j\ne i}\zeta_{ij}+\mathbf{1}[i=R_0]\rho .
\end{equation}
Use the checked edge copies for this occurrence. Each edge appears
twice. At its clearing final turn \(R_0\) adds \(\rho\) to the sum
of all \(Z_i\) and privately releases the complete list. A
nonclearing final turn releases abort. The scheduler may delay
different turns independently. See Section~\ref{sec:stopped} for
the local deletions.

\subsection{Forward sampling through the gates}\label{sec:forward}

The simulator has no private honest input. At each honest input
speaker's turn choose \(E_x\) fair and save it as soon as the outbox
is frozen, even before dispatch. On takeover obtain the original
\(x\) and set \(r=E_x+x\) for a formed outbox. Otherwise choose
\(r\) fair. A change of control during the echo can lead to a
different accepted value \(E'_x\). At the eligible agreement guard
after all input echoes submit precisely \(E'_x+r\) for each then
corrupt coordinate using its assigned mask. The service uses
original inputs elsewhere. If the checks fail to support this cut,
stop before evaluation. Receive corrupt lists at evaluation and
each newly corrupt list on the corresponding takeover. There is
no resubmission.

At each honest gate disclosure draw the outgoing \(A\) or \(B\)
as a fresh fair bit. Save the honest message and use the verified
public value for dependent expressions. Process malformed and
false prefixes with the actual checks. Keep nominal shares even
for parties that later refuse. On exposure, construct the owner's
base cells in circuit order using its earlier local shares and the
public coefficients.
\begin{enumerate}
\item For a local product put \(a=A+x_i,\ b=B+y_i\) for the
respective honest outboxes already formed. Use fresh independent
bits for unused coordinates and put \(f=ab\).
\item At \(S\) set \(d=A+x_i\) if formed, otherwise fair. At
\(T\) set \(v=B+y_j\) if formed, otherwise fair. With a fixed peer
use Table~\ref{tab:raw} at \(\xi=0\). With a free peer draw the
local \(p\) or \(\tau\) fair and save the indicated restriction for
the peer.
\end{enumerate}
Future unused terms require no unknown wire values. Thus the full
local record can already be reported during input echo, before
submission. For a stopped party keep needed nominal assignments
privately and report only the surviving fields. Before output
preparation choose the exposed party's unused \(\rho\) and its
incident edges to free peers independently, retaining both copies
and respecting edges fixed at earlier losses.

\paragraph{Why either exposure order works.}
Fix all inputs for analysis. In circuit order exchange each used
fresh mask for its announced translation given earlier shares.
The substitution is triangular. With two free sides and both masks
used, one fair \(p\) remains. For fixed \(d,v\) the map
\(p\mapsto\tau=p+dv\) is a permutation. If only one mask was used,
the other is still free. With one side fixed the remaining side's
local mask is the only free bit. Each future honest disclosure has
the same fair weight for every preceding sharing. Thus either order,
including a takeover between \(A\) and \(B\), uses local substitutions
of equal weight. Independence of the wire shares is unnecessary.
The next two subsections show that proofs and outputs impose no
further condition on the preceding sharing.

\subsection{Interrupted proofs}\label{sec:partial}

Run verifier tables and challenges literally, including checks of
false attempts. For an honest proof use Lemma~\ref{lem:opening}
at the freeze of sums and of the requested vector. On exposure
apply it to the reconstructed cells and the actual saved prefix.
Use the holder's tags even if the verifier rejects. Include local
status, reservations, installed fields, held messages, any retained
offset and actual verifier state. This covers a verifier lost first,
a takeover between sums and challenge, and a stopped trial. Local
burns take precedence over reconstruction.

\subsection{Nominal output vectors and further exposures}\label{sec:nominal}

At the eligible output guard before any output opening draw one
\emph{complete nominal vector} per occurrence. Write \(H\) for
the then honest parties, \(C_{\mathrm{now}}=P\setminus H\) and \(Y\) for the
prescribed bit. Compute \(Z_{C_{\mathrm{now}}}\) from the assigned shares and incident
edges even if a corrupt party will send something else.
\begin{itemize}
\item If \(R_0\in C_{\mathrm{now}}\), the list gives \(Y\). Choose the vector on
\(H\) uniformly subject to
\[
   \sum_{i\in H}Z_i=Y+\rho+\sum_{i\in C_{\mathrm{now}}}Z_i .
\]
\item If \(R_0\in H\), take all entries on \(H\) independently fair
without asking for \(Y\).
\end{itemize}
Draw independently across occurrences, including repeated wires.
Send only the honest entries as scheduled. Check deviating claims
without replacing the nominal entries by the deviations.

\paragraph{Incidence and sampling.}
For fixed shares, the binary incidence matrix of the complete graph
on \(H\) has image the even-parity vectors. Every column is even,
and the star at one vertex spans this space. Each image point has
the same number of preimages. A hidden recipient's mask fills the
extra parity. This reasoning includes a singleton and arbitrary
previously fixed mixed edges. Thus every earlier sharing giving the
prescribed outputs to \(C_{\mathrm{now}}\) induces the same vector law.

On a new takeover of \(i\) reconstruct \(w_i\) as above. If
\(i=R_0\), use the returned \(Y\) to set
\begin{equation}\label{eq:rho}
  \rho=Y+\sum_{j\in P}Z_j
\end{equation}
from the nominal vector. Keep the earlier incident assignments.
Sample the edges to remaining hidden vertices subject to the sum
forced by~\eqref{eq:output} at \(i\), choosing all but one freely.
At least one such vertex remains after every legal exposure.
Save both copies.

After removing \(i\), the residual equations on \(m\ge1\) vertices
have the required parity by~\eqref{eq:rho} or by the existing mask.
If the mask is still hidden this parity determines it for counting
purposes only. The residual edge assignments number
\[
 2^{\binom m2-(m-1)}=2^{(m-1)(m-2)/2},
\]
independently of the allowed incident choice and earlier sharing.
The successive draws are therefore uniform even for history-dependent
exposures. A premature stop merely marginalizes the entries never sent.
A takeover between a message and its proof receives the corresponding
partial report.

\subsection{Stopped and released parties}\label{sec:stopped}

At its actual final turn authorize the whole list at a clearing
recipient and abort otherwise. An unperformed turn stays pending.
At stop or release erase the remaining private protocol work for
that name. Retain public records, original input, status and any
delivered list or abort. A stopped vertex remains in the nominal
equations. On its takeover use the original input and, if evaluated,
even a suppressed prescribed list for private reconstruction.
Only surviving fields enter the report. Accepted coefficients govern
downstream shares. The actual frozen value constrains an earlier
outbox even after a substitute wins.

For fixed input labels on good paths every actual release equals the
prescribed result or the authorized abort. An immediate new call or
takeover may depend on it before any other release. Feedback can go
directly to the environment. A prefix stopped during a proof or
release needs no fictitious completion.

\subsection{Optional last takeover}\label{sec:last}

This variant lies outside Theorems~\ref{thm:personal}--\ref{thm:markers}.
The \(k-1\) cap leaves a party to serve. One can also define a
variant returning the same fields on a last takeover and ending
honest processing. Before \(K\) simulation is literal. Thereafter
use the rules above, with no new free peer when the last opposite
side is fixed. If the output vector exists, every edge at its last
vertex is already fixed. Summing~\eqref{eq:output} gives~\eqref{eq:rho}
because the nominal shares sum to \(Y\). Subtracting the satisfied
equations leaves exactly the last vertex equation, even when its
own mask first becomes known on this report. Without evaluation
there is no output vector. This variant does not enlarge the
allowed early family.

\section{Composition, capacities and error bounds}\label{sec:composition}

\subsection{One simulator for the preparation and every call}\label{sec:one}

\begin{proof}[Proof of Theorem~\ref{thm:many} and sufficiency in Theorem~\ref{thm:personal}]
Maintain one public packet adapter and one authority record across
the preparation and every call. The table includes the observation
immediately after a local action, even if the scheduler stops there.
At \(K\), separately on each partition
\((C_{\mathrm{early}},L,W)\), the equality \(P_1\nu=P_2\nu\)
gives \(\dist(P_1\mu,P_2\mu)\le2\dist(\mu,\nu)\).
Each edge changed inside \(L\cup W\) meets \(W\) and contributes
at most \(2\cdot2^{-h}\) before this doubling.
Charge ternary exhaustion just once. The remaining changes are
exact outside the first erroneous uses counted in~\eqref{eq:call}.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.18\linewidth}Y>{\raggedright\arraybackslash}p{.19\linewidth}@{}}
\toprule
Boundary & Action and reportable state & Charge\\
\midrule
Freeze, post, lock, installation &
Run literally. Distinguish the held outbox, each individual post
and the first installed winner. Before \(H_i\) report live work.
Immediately after \(H_i\) report retained owner work and the outbox,
even before dispatch. & None\\
Stock guard &
Absent or ineligible \(K\) licenses no application use. At eligibility
refresh all \(W\) once by Lemma~\ref{lem:stock}, before projecting to
clearers. & \(\varepsilon_{\mathrm{stock}}\) once\\
Admission and input guard &
Consume one fresh named slice. Run preprocessing literally. At
eligibility forget just the free coordinates of Lemma~\ref{lem:joint}
for all survivors. Before a negative turn retain live work, then delete locally. &
First bad use per call, \eqref{eq:call}\\
Echo and agreement &
On takeover bind \(r=E_x+x\) to a formed outbox. At eligible
agreement submit \(E'_x+r\) once for exactly the then-corrupt inputs.
Otherwise no evaluation. & None further\\
Gates, proofs and burns &
Save frozen values and use accepted coefficients downstream.
Report live reservations. Burn at the respective opening and check,
or on failure. & None further\\
Output guard &
At eligibility draw one full nominal vector per occurrence.
Constrain parity for a corrupt recipient. For an honest one draw
freely and bind \(\rho\) by~\eqref{eq:rho} on exposure. & None further\\
Final turn and takeover &
Release locally once. At any takeover assemble all names, stopped
states, unused positions and port rights atomically before feedback. &
None further\\
Charged failure &
Preserve submissions, releases and future reports. Use only available
aborts and defer otherwise. & No second charge\\
\bottomrule
\end{tabularx}
\end{center}

\emph{Exceptional continuations.}
A missing frame leaves the corresponding wait in force. A malformed
field uses its actual default and latch. Before an eligible agreement
a stopped call can only abort or remain pending. A detected bad use
or exhausted index sampler permits discontinuing the comparison on
that mass. Continue with the recorded authority, queues and available
state. Before evaluation keep a stopped call unevaluated. After
evaluation keep its unique submission and all prior releases, including
suppression decisions. With no corruption an input-dependent abort
may be unavailable. In that case defer the pending release, including
after exhaustion. Never retract a result, invent a new takeover or
refuse a later report. Preserve all existing fields and give fixed
defaults for unconstrained missing work on an exceptional path.
Other calls continue. An analytic bad event need not be recognized by
the simulator to bound the distance.

First compare the stock. For the remaining changes one may telescope
by public name, including the scheduler and other calls in each
continuation. For fixed stock labels the slices have product free
coordinates. The changes of variables on one slice preserve the
other labels and the recorded external controls. A skipped name
incurs no change. Even if a private release chooses the next circuit
and exposure, the two kernels agree for the same original input
labels and append identical normal operations to those histories.
Induction on events includes atomic reports across names. There is
no independence assumption on the initial state or admissions.

Charge first erroneous uses on the actual experiment after the
stock comparison. Check an invalid affine attempt with the real
verifier table. On false acceptance against a still honest witness
the exceptional rule applies. The simulator can compare a lost
owner's accepted expression to its assigned values. It need never determine whether a deleted table
would have admitted a different bit. The prefix estimates use no
randomness assertion conditional on a simulator's entire private tape.

Equations~\eqref{eq:counts} and~\eqref{eq:call} give the bounds
below. Taking a single name proves sufficiency for the personal
policy. Separately initiated preparations can also be composed on
disjoint isolated ports with the early rule for each. Their errors
add even with correlated initial states.
\end{proof}

\subsection{Statistical security and honest completion}\label{sec:bounds}

For a name with the capacities in~\eqref{eq:counts} put
\begin{equation}\label{eq:call}
\begin{aligned}
 \varepsilon_{\mathrm{call}}={}&T_0\,2^{-\lceil m_0/2\rceil}
       +F_{\mathrm{all}}(11/14)^\ell\\
 &+(k^2R_c+kL_0+kB_0)2^{-\lambda}
       +2B_0(3/4)^\lambda\\
 &+\ell F_{\mathrm{all}}R_{\mathrm{all}}\,2^{-2\lambda}.
\end{aligned}
\end{equation}
The first line counts elementary verifications and false local
proofs. The second covers inconsistent assignments, erroneous local
products, false candidate equations and defects at the two possible
owners. There are at most \(\ell F_{\mathrm{all}}R_{\mathrm{all}}\)
index draws. With \(j\ge1\) choices the least enclosing power of
two is below \(2j\), so rejection costs at most \(1/2\) per attempt.
The \(2\lambda\) attempts give the last line. Successful draws are uniform. These are
joint event bounds at specified surviving witnesses. No union over
schedules is used.

The live distinguishing error is bounded by
\begin{equation}\label{eq:total}
 \varepsilon_{\mathrm{live}}\le\min\left\{1,\varepsilon_{\mathrm{stock}}+\sum_a\varepsilon_{\mathrm{call},a}\right\}.
\end{equation}
Only preparation carries the partition factor,
\(3^k2^{-h}=(3/4)^k2^{-\lambda-4}\). The per-name counts
in~\eqref{eq:counts} are polynomial independently of the maximal
list length \(g\). Even if expansion is expensive,
\(w_{\max}\le g\le2^k\) for listed sharing. Thus
\eqref{eq:allocation}--\eqref{eq:sizes} give
\(s\le\mathrm{poly}(\lambda)2^k\) and
\(n\le\mathrm{poly}(\lambda)2^{2k}\). Consequently
\(2En\,4^{-2h}\le\mathrm{poly}(\lambda)2^{-4\lambda-6k}\).
All terms are negligible under the stated sequence convention.

For the \hyperref[def:realization]{completion clause}, ideal
intersection words always agree, even on fallback questions. Under
fair all-honest service the helper contributions arrive unchanged.
Induction through the waits by Lemma~\ref{lem:installation}, the
guards and the circuit identities gives correct delivery unless
a charged failure or a shortage occurs. A conservative bound is
\begin{equation}\label{eq:honest}
 \min\left\{1,\varepsilon_{\mathrm{stock}}+\sum_a
       \bigl(\varepsilon_{\mathrm{call},a}+B_{0,a}\exp(-N/2)\bigr)\right\}.
\end{equation}
The shortage term belongs only to honest failure. Untrusted
equipment can cause input-free preparation failure at its actual
turn. Withholding by a faulty identity has no progress guarantee.

\section{Why the entry family must satisfy the criterion}\label{sec:necessity}

The positive proof exploited the freedom to erase work before
disclosing a packet. At entry no such erasure has yet occurred.
A private selector then gives a finite obstruction to two
coalitions covering the parties.

\subsection{The two comparisons}\label{sec:comparisons}

Partition \(P\) into nonempty \(A,B\). Both sides may have many
cooperating parties. Make two separate comparisons for the same
public task and real protocol.

\begin{enumerate}
\item With \(A\) taken over at entry, a fixed forwarding adversary
has one causal live simulator independent of the exterior. The
exterior may keep private classical and quantum registers. It owes
the simulator no code, inverse, private workspace or advice about
fresh inputs.
\item With \(B\) taken over at entry, require comparison for the
composed context and every score test below. The ideal service gives
\(B\) at most one classical selection and no other information from
\(A\).
\end{enumerate}

Fix a legal public rule for the service and a finite observation.
Write \(\delta\) for the probability of failure in the corresponding
honest execution with ideal equipment independent of the selector
data. Abort, wrong delivery and still pending at that observation
are failures. The registered lengths, public prefix and scheduling
rule are fixed independently of the private choice. There is no
selector leakage before submission.

\paragraph{Statistical observations.}
At fixed parameter use one prompt fair rule. Write
\(\delta_N=1-\Pr[\text{correct delivery by opportunity }N]\),
where \(N\) here counts service opportunities. Apply
Proposition~\ref{prop:selector} at each finite \(N\), using the same
forward simulator and the uniform errors of
\hyperref[def:realization]{realization}. At \(m=2,n_{\mathrm{sel}}=1\)
this gives
\begin{equation}\label{eq:limit}
 2\delta_N+2\varepsilon_A+\varepsilon_B\ge\tfrac12,
 \qquad \delta_N\downarrow\delta_\infty .
\end{equation}
The events of correct delivery increase to eventual correct
delivery because decisions are irrevocable. Thus the same inequality
holds with eventual failure \(\delta_\infty\), before taking any
limit in the security parameter.

\paragraph{Computational observations.}
For \emph{each candidate} used in a computational comparison require
a public polynomial observation with small honest failure, efficient
controllers and equipment, forwarding simulator, driver, independent
ancillas and tests. Both comparisons must cover that same protocol,
task and observation. The second comparison can then be computational.
Prompt delivery supplies such a schedule for the polynomial-cost
construction. Eventual service by itself supplies no polynomial cutoff.

\paragraph{Interfaces in both cases.}
The public wire interface is connectable on either side of the cut.
Each side can authenticate messages for its own members. Public
observations include same-side link traffic and scheduling.
There is no trusted setup, privileged cross-cut signal, nonlocal
clock, concealed further takeover or private input notification
to the simulator. Honest controllers get no notification of the
corrupt set. Consider the designated honest equipment, efficient in the computational comparison.
When \(A\) is corrupt, the source can give the exterior control of the \(A\)
parts and leave independent dummy ports at the corrupt sites. When \(A\) is honest,
\(A\) controls the same parts in the same representation. This preserves the joint active
state and the law of the \(B\) parts. If laboratories must be Type~III factors,
tensor the finite active matrix algebras with inactive Type~III
factors in fixed normal states. This preserves the probabilities
without approximating general normal states.

\subsection{A finite selector inequality}\label{sec:selector}

A designated party of \(A\) holds \(m\) independent uniform
\(n_{\mathrm{sel}}\)-bit strings \(X_1,\ldots,X_m\). A designated party of \(B\)
has an independent private uniform index \(J\) and alone receives
\(X_J\). Other inputs and lists are empty. Here \(m\) is a power
of two and \(m,n_{\mathrm{sel}}\) are polynomial for an efficient circuit.
Allow \(m=1\), when the scalar bound is vacuous. Even a zero-bit
string gives the trivial case \(q=1\). For growing \(m\) use a common
bound on all score thresholds, for instance allowing a nonuniform
choice of the threshold.

\begin{proposition}[Selector scores]\label{prop:selector}
Let \(\varepsilon_A\) bound the first comparison's error on correct
delivery, and \(\varepsilon_B\) the largest second-comparison error on
the score events below. Put \(q=2^{-n_{\mathrm{sel}}}\), \(Z\sim1+\Bin(m-1,q)\)
and \([x]_+=\max(x,0)\). Then
\begin{align}
 \delta+\varepsilon_A
 &\ge \frac1m\sum_{j=1}^m [\Pr(Z<j)-\varepsilon_B]_+ ,
 \label{eq:tail}\\
 \delta+\varepsilon_A+\frac{m-1}{m}\varepsilon_B
 &\ge \frac{m-1}{m}(1-q).
 \label{eq:scalar}
\end{align}
In particular \(m=2\) requires
\(2\delta+2\varepsilon_A+\varepsilon_B\ge1-2^{-n_{\mathrm{sel}}}\).
\end{proposition}

\begin{proof}
\emph{1. Delivery with \(A\) corrupt.}
The exterior privately gives the honest \(B\) party its choice,
without using that choice to control anything on \(A\). It operates
the honest \(A\) controllers privately on the independent reference
strings, with the indicated equipment and public schedule. A fixed
dummy relay handles public traffic. Its registered corrupt inputs
can be constants. Give no result feedback. The test inspects actual
honest delivery at \(B\). On the real interface success is at least
\(1-\delta\) by equality with the scheduled honest execution.

Enforce legal histories through submission. Private \(A\)
controllers determine their outgoing packets, local waits,
erasures and same-side deliveries. Their public copies remain
available as on authenticated links. Across the cut they accept
only \(B\)-originating traffic and public scheduling actions.
Ignore unsupported commands and count an illegal history,
unannounced intervention or extra takeover as failure. Use a fixed
observation budget. Missing submission cannot lead to ideal
delivery. The test need only observe the delivery and public
legality, never the hidden submission.

On the ideal interface success requires a single submitted vector
\(Y\) with \(Y_J=X_J\). Let \(D\) be its number of correct entries,
zero on prefix failure or invalid submission. The joint law of
\(X,Y\) through submission, including absence, is independent of
\(J\). All exterior controls up to this point ignore it and the
ideal replies reveal nothing about the honest choice. Consequently
\begin{equation}\label{eq:delivery}
 1-\delta-\varepsilon_A\le \mathbb{E}[D]/m .
\end{equation}

\emph{2. Identity of the public interfaces.}
View the fixed simulator for the relay, its public driver and the
service replies up to submission as one causal process on the
\(B\) side. Its remaining connection is precisely the public
interface of the private \(A\) controllers. Before submission the
replies require only fixed corrupt input labels, public lengths
and choice-independent control data. Its \(B\) instrument rights
are ordinary \(B\)-side rights. The original dummy \(A\) ports
are independent local systems. The submitted vector is a classical
local output of this process.

Connect the process to ordinary honest \(A\) controllers with the
same input law. Their quantum systems and private work now reside
at the honest sites. This preserves the initial state on active
interfaces. On each legal prefix the public deliveries induce the
same next instrument and queue updates, including traffic internal
to \(A\) that the ordinary scheduler can deliver. Induction preserves
the subnormalized law, stopping at the same public failure
conditions. This needs neither hidden \(A\) work nor sender rights
for \(A\) at \(B\). It uses one fixed causal component independent
of the private computation at \(A\). In the computational case the entire
component, including its instance-independent ancillas, is efficient. An interface with inverse access to the exterior or an
extra simulator-only service port would invalidate this step.

\emph{3. Score domination with \(B\) corrupt.}
Keep a reference copy of \(X\) outside and test whether the local
classical output matches at least \(j\) entries, for each
\(1\le j\le m\). These are efficient tests of the preceding law.
The reference holder returns no feedback. In the ideal \(B\)
service, conditional on the selected index and
answer, the other \(m-1\) strings are independent uniform even
given a proposed vector based on that information. Their matches
have the binomial law. Give full credit on the selected coordinate,
including when it was omitted. A free answer also upper bounds
the no-query case. It follows that
\[
  \Pr(D\ge j)\le\min\{1,\Pr(Z\ge j)+\varepsilon_B\}.
\]
Use \(m-\mathbb E[D]=\sum_{j=1}^m\Pr(D<j)\) and
\eqref{eq:delivery} to obtain
\eqref{eq:tail}. The \(j=1\) term vanishes and
\(\mathbb{E}[Z]=1+(m-1)q\). Dropping positive parts on the remaining
terms gives~\eqref{eq:scalar}.
\end{proof}

For the scalar score constraints alone, the envelope
in~\eqref{eq:tail} is optimal. Move up to \(\varepsilon_B\) mass from
the lowest scores of \(Z\) to score \(m\), splitting the last
atom if necessary. Every lower tail becomes
\([\Pr(Z<j)-\varepsilon_B]_+\). This distributional calculation makes
no protocol attainability claim. Under the common score bound,
as \(m,n_{\mathrm{sel}}\to\infty\) the lower limit of
\(\delta+\varepsilon_A+\varepsilon_B\) is at least one
by~\eqref{eq:scalar}. Only one submission is used.

\subsection{Covering pairs and the scope of necessity}\label{sec:cover}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:personal}]
Every allowed early set is allowed at entry. If \(U,V\in\mathcal{A}\) cover
\(P\), the nonempty complement \(P\setminus U\) is contained in
\(V\), hence belongs to \(\mathcal{A}\). Both \(U\) and this complement
are nonempty since the covering sets are proper. Use them as
\(A,B\) in Proposition~\ref{prop:selector}. Already
\(m=2,n_{\mathrm{sel}}=1\) in~\eqref{eq:limit} excludes simultaneous
negligible errors on any infinitely recurring sequence of covers.
Use nonuniform covering witnesses or efficiently supplied ones
where efficiency is required. A finite exceptional set of parameters
alone gives only the instance inequalities. Conversely the absence
of a covering pair is exactly~\eqref{eq:q2}, used in
Section~\ref{sec:raw}. Two threshold sets cover at most \(2t\)
parties, and when \(2t\ge k\) one can partition \(P\) into two
nonempty sets of size at most \(t\). This proves the claimed
threshold and also the exact uniform adaptive cap.
\end{proof}

More generally, if one downward-closed family has the live
guarantee and another the second computational comparison, no
member of the first and member of the second can cover \(P\).
Here the efficient observation and context hypotheses above apply.
The earlier asynchronous obstruction~\cite[lines 1883--2029]{pw-v100}
and the synchronous two-string bound~\cite[lines 2068--2209]{pw-sync}
motivate these two comparisons. The full computational entry range of
v1.0.0~\cite{pw-v100} contains the complement of every nonempty live
entry set. A single plain protocol cannot retain that range
alongside a nonempty live entry guarantee under these comparisons.
The argument gives no sufficiency criterion for two different
security notions and no lower bound on inverse calls by a closed
simulator.

\section{Public markers and other deadlines}\label{sec:markers}

\subsection{A common milestone}\label{sec:milestone}

The first honest turn following installation of the third inboxes,
if reached, follows \(H_i\) at every party still honest. Indeed all
of them have locked by Lemma~\ref{lem:installation}. Permanence
then precludes any future early loss. Thus a policy keeping its
entry restriction through this event and allowing any weaker caps
thereafter, up to \(k-1\) total, is achievable exactly when the
entry family is \(Q_2\). The later stock guard or the beginning of
registration would also suffice. A readiness claim by a corrupt
identity does not establish this milestone.

\paragraph{Transfer of an idle prefix.}\label{par:transfer}
A coalition attained through a fixed legal public prefix can serve
as an entry coalition for Proposition~\ref{prop:selector} if honest
states and ports are untouched, the acquired ordinary rights are
intact, and the honest suffix ignores the prefix. Use publicly fixed
actions independent of any acquired private data, with inputs fixed
independently at admission. The driver supplies the appropriate
prefix to each comparison and then connects the ordinary links.
The active state and next public operations in the suffix therefore
agree as in step 2 of the proof, even for different fixed prefixes.
Require efficient prefixes for computational comparisons.

\subsection{A cap based on distinct authenticated authors}\label{sec:countmarks}

An honest \emph{marker} is a separate public post made after
entering the combination turn. It can go to the next identity
cyclically on a reserved link label. Observe it at posting. It has
no payload or acknowledgment, consumes no ordinary slot and is
never read by the honest protocol logic. Each honest party may
post one, adding at most \(k\) frames. A corrupt identity can
mark at any time. Count distinct authenticated authors. The cap
\(b(m)\) of Theorem~\ref{thm:markers} constrains allowed schedules.
The parties neither test nor enforce it.

\begin{proof}[Proof of Theorem~\ref{thm:markers}]
Monotonicity gives \(u_0\le b(u_0)\), hence a nondecreasing
sequence stabilizing after at most \(k\) strict increases at
\(b(u_\infty)=u_\infty\). Before the first honest marker, every
marked author is already corrupt. If at most \(u_\infty\) parties
are corrupt, there can be at most \(u_\infty\) marks, so the
permitted total cannot exceed \(b(u_\infty)=u_\infty\). This is
inductive from \(b(0)\). Once an honest marker appears, the
common milestone has occurred. All early losses are therefore
within the cap \(u_\infty\), also on paths with no honest post.
Theorem~\ref{thm:personal} gives sufficiency for \(2u_\infty<k\).

Conversely leave every honest controller idle. For any target
set of size \(s\le u_\infty\), take its first \(\min(s,u_0)\)
members and let them mark. When all \(c\) current members have
marked, grow to \(\min(s,b(c))\), mark the new members and
repeat. This reaches \(s\). Stop taking over parties and run the
ordinary public service schedule, ignoring the independent
marker traffic.
These prefixes satisfy the transfer conditions above. Thus if
\(2u_\infty\ge k\) two attainable sets partition \(P\) and
Proposition~\ref{prop:selector} proves necessity.
\end{proof}

\paragraph{One jump and a staircase.}
If the cap jumps from \(t<k-1\) to \(k-1\) at \(q\) distinct marks,
the exact test is
\[
      2t<k\qquad\text{and}\qquad q>t .
\]
For \(q\le t\) corrupt authors alone can trigger the jump before
any work. For \(q>t\) the first \(q\) marks must include an honest
post. For a multistep example take \(k=9\).
\begin{center}
\small
\begin{tabular}{@{}l*{10}{r}@{}}
\toprule
Distinct authors \(m\)&0&1&2&3&4&5&6&7&8&9\\
\midrule
Cap \(b(m)\)&1&3&4&4&4&8&8&8&8&8\\
Earlier jump&1&3&4&4&8&8&8&8&8&8\\
\bottomrule
\end{tabular}
\end{center}
In the first policy iteration follows \(1\to3\to4\) and stops.
Moving the final jump from five marks to four makes eight losses
reachable before any honest work.

\subsection{Identity-dependent permissions}\label{sec:identities}

For a marked set \(M\), let \(\mathcal B(M)\) be the downward-closed
family of permitted total sets. Assume it contains \(\varnothing\),
consists of proper subsets and grows monotonically with \(M\).
Let \(\mathcal R\) be the least collection containing the empty set
and closed under the rule
\begin{equation}\label{eq:reach}
 C\in\mathcal R,\quad C\subseteq D,\quad D\in\mathcal B(C)
       \quad\Longrightarrow\quad D\in\mathcal R .
\end{equation}
Write \(\downarrow\mathcal R=\{U:U\subseteq C\text{ for some }
C\in\mathcal R\}\).

\begin{corollary}[Identity policies]\label{cor:identity}
The exact criterion for detached identity markers is
\(Q_2(\downarrow\mathcal R)\). The positive resource bound uses
the explicit list of maximal sets of this closure.
\end{corollary}
\begin{proof}
Before an honest mark \(M\subseteq C_{\mathrm{now}}\). Monotonicity
gives \(\mathcal B(M)\subseteq\mathcal B(C_{\mathrm{now}})\), so
each legal addition keeps the corrupt set in \(\mathcal R\).
Conversely realize each step of~\eqref{eq:reach} by marking all
of \(C\) and then growing to \(D\). Downward closure permits the
intermediate additions. Thus \(\mathcal R\) describes attainability
before any honest work. All early losses lie in the set reached
before the first honest mark, or within the current set if no
such mark has appeared. This gives sufficiency.

For necessity a subset of a reachable set might require additional
authors to mark. Enlarge the two sets witnessing failure of
\(Q_2(\downarrow\mathcal R)\) to reachable
\(U,V\) covering \(P\). They may overlap. Both \(U\setminus V\)
and \(V\setminus U\) are nonempty because \(U,V\) are proper.
Place the strings in the first difference and the choice and only
nonempty output in the second.

Use \(A=U,\ B=P\setminus U\) in the first comparison and
corrupt \(V\) in the second.
The extra identities \(U\cap V\) have no private data or results.
Include their honest routines locally on the \(V\) side in the
second comparison, with the equipment and public sender rights
available there. Use the ordinary public links for interactions
with the remaining honest \(U\setminus V\). Together these are
the same \(A\) controllers as in the first comparison, with
identical initial joint state and public controls. The two fixed
marker histories meet the idle-prefix conditions above.
The overlap reveals no extra selector coordinate. The score proof
therefore applies without assuming that either smaller complement
is itself reachable.
\end{proof}

For the cost convention of Section~\ref{sec:results} supply the
maximal list explicitly. Deriving it from a succinct policy can be
expensive. Also the cap here counts total losses. Under a purely
personal early cap, a helper lost after \(H_i\) can mark without
ever becoming early. A count of marks alone has a different
meaning under that policy.

\subsection{Elapsed time and scope}\label{sec:time}

Suppose external time or permitted opportunities can all be spent
while honest controllers and packets remain idle. For every claimed
coalition require a finite prefix satisfying the
\hyperref[par:transfer]{transfer conditions}, with no extra signal.
The downward closure of the attainable coalitions must be \(Q_2\) by the same
overlap argument. If every allowed total set is so attainable, the
condition also suffices by Theorem~\ref{thm:personal}. In particular
a monotone time-only cap must stay strictly below half at every
such deadline.

These conclusions require detached markers or the stated attainability
premise. A policy keyed to an informative transcript, a private
signal or a forced honest operation needs a separate reachability
argument. The converse gives no general lower bound on preparation
length and does not move a takeover following erasure back to entry.

\section{Why an output may have to remain pending}\label{sec:pending}

The entry criterion concerns privacy and simulation. There is an
independent obstacle to progress even for a receiver that needs
only a copy of a single bit. In this section the honest service
uses every original input and must meet its error guarantee under
every fair schedule. There is no failure detector.
Both silence bounds continue the argument of the asynchronous
v1.0.0~\cite[lines 2053--2238]{pw-v100}. A universal requirement to
decide, even by abort as in~\cite[Definition~3]{ahr}, would apply
also under silence whenever that schedule is admitted.

\begin{proposition}[A silent sender]\label{prop:pending}
Suppose an honest receiver must copy a sender's bit, with error
at most \(\varepsilon\) in every fair all-honest execution.
Count abort, wrong output and nontermination as honest errors.
If, with the sender silent from entry, the receiver must decide
a value or explicitly abort with probability at least \(1-\beta\),
then necessarily
\begin{equation}\label{eq:pending}
                 2\varepsilon+\beta\ge1 .
\end{equation}
Thus perfect honest correctness forces pending almost surely on
the silent execution described below.
\end{proposition}

\begin{proof}
Fix the other inputs and an initial state independent of the
sender's private input \(x\). Use a fixed local service rule on
the receiving side independent of \(x\), with no observation of
the silent sender. It can serve enabled local actions and packets
cyclically, allowing idle opportunities. Write \(q_n(y)\) for the
probability of an irrevocable decision \(y\) by the \(n\)th
opportunity. The decision alphabet includes abort and excludes
pending.

For each \(x,n\) an all-honest execution can start with exactly
these \(n\) opportunities by postponing all sender actions and
cross-cut traffic. The initial restriction, controls and instrument
updates on the receiving side are identical. Now serve the whole
network fairly. No continuation can revoke an existing decision.
This argument uses a separate fair extension of each finite prefix.
It never requires an infinite silent schedule to be fair.

For a required zero all decisions except zero are errors, and for
a required one all except one are errors. Adding the two honest
error bounds gives
\[
 p_n+q_n(\mathrm{abort})\le 2\varepsilon,\qquad
 p_n=\sum_y q_n(y).
\]
Every decision is counted at least once and abort twice. Pass to
the increasing limit \(p=\lim_n p_n\) at the fixed parameter.
The promised decision mass satisfies \(1-\beta\le p\le2\varepsilon\),
which proves~\eqref{eq:pending}.
\end{proof}

\paragraph{General acceptable sets.}
Let \(G_x\) be the acceptable answers for \(x\), with honest error
at most \(\varepsilon_x\). The same prefixes and monotone convergence give,
for \(q(y)=\lim_n q_n(y)\),
\[
 \sum_{y\notin G_x}q(y)\le\varepsilon_x .
\]
For common error \(\varepsilon\) let
\(v=\max_\mu\min_x\mu(G_x)\), with \(\mu\) ranging over distributions
on the finite decision alphabet. For \(p>0\), some \(x\) has
\((q/p)(G_x)\le v\), hence \(p(1-v)\le\varepsilon\). The same
inequality is immediate at \(p=0\) and vacuous at \(v=1\).
For \(v<1\) we obtain
\[
 p\le\min\{1,\varepsilon/(1-v)\}.
\]
For \(d\) distinct deterministic answers, summation and the uniform
distribution give \(v=1/d\). To see sharpness at the level of decision
laws, with probability \(p\) guess uniformly and otherwise wait for
the authentic value. The honest error is \(p(1-1/d)\). This witness
makes no privacy or UC claim.

The silent-execution conclusion applies whenever the model admits
that execution. Even with no permitted corruption, the finite-prefix
bound rules out a fixed latency guarantee at sufficiently small error
under arbitrary delay. Eventual all-honest completion remains possible.
If correctness is guaranteed only at polynomially bounded observations,
use the corresponding finite-prefix inequalities. The limit above
uses a uniform all-fair-schedules guarantee at fixed parameter.

\section{Relation to earlier work}\label{sec:context}

\paragraph{What abort and composition promise.}
Appan, Heath and Ren~\cite[Definition~3, p.~6]{ahr} require a
decision at each honest party. Here a withheld packet can leave even
abort pending. Proposition~\ref{prop:pending} quantifies the cost of
requiring a decision with every original honest input still required.
Ji and Song~\cite{js} combine asynchronous MPC with abort at
\(n=3t+1\) with common-set selection. Our service fixes all originals
at admission, uses all still-honest inputs at evaluation and permits
waiting for required frames. These thresholds answer different
questions. Cohen, Forghani, Garay, Patel and Zikas~\cite[Sections~1.2,
3--4]{cfgpz} study asynchronous parallel composition and its core-set
problem. Theorem~\ref{thm:many} realizes a particular bounded service
by disjoint allocations and persistent authority. It supplies no
black-box composition theorem for arbitrary protocols.

\paragraph{Earlier versions and contributions.}
In the asynchronous v1.0.0~\cite{pw-v100}, lines 308--518 give
ordered installation, 519--914 the public-question estimates and
extraction, and 1251--1691 the checks and reports. Lines 1883--2029
treat live interleaving with a receiver-triggered public randomness
service and an earlier obstruction. Its closed computational comparison
is separate. Lines 2053--2238 give both the binary and acceptable-set
silence arguments of Section~\ref{sec:pending}.

The computational synchronous v1.0.0~\cite{pw-adaptive} precedes
the synchronous v1.1.0~\cite{pw-sync}. In the latter, lines 134--161,
363--795 and 1221--1883 give statistical live computation with one
device use per site, helper offsets, two exchanges, a common public
deadline, early \(Q_2\) and late \(k-1\). Lines 2068--2209 give
the two-string selector bound.

Here Section~\ref{sec:prep} forms the two owners' differences and
the helper return in a single third outbox at each site, without
waiting for another third-phase message. Individual retirement
requires a joint replacement over early losses, late losses and
survivors, even while a peer retains its short image. Section
\ref{sec:composition} accounts once for that stock under interleaved
use without a randomness service. Sections~\ref{sec:necessity}
and~\ref{sec:markers} give the simultaneous score envelope and
detached count and identity policies.

\paragraph{Simulation interfaces.}
Canetti and Fischlin~\cite{cf} treat plain-model UC commitments.
Canetti, Kushilevitz and Lindell~\cite[pp.~68--86]{ckl} study
limitations of universally composable two-party computation without
set-up assumptions. Unruh~\cite{unruh} develops quantum UC for
multiparty computation. Proposition~\ref{prop:selector} specifies
the observable schedule and ideal information before submission,
including the case of private exterior quantum memory.

Goyal, Liu-Zhang and Song~\cite{glzs} study asynchronous statistical
MPC communication with asynchronous complete secret sharing.
Bartusek et al.~\cite{bartusek} study locality and communication
with abort. Our frame counts concern the waits for installation.
Watrous~\cite{watrous} studies quantum rewinding, Coladangelo et
al.~\cite{coladangelo} superposition-secure zero knowledge,
Chiesa et al.~\cite{chiesa} rewinding for succinct arguments and
Bartusek and Januzelli~\cite{bj} barriers to quantum extraction.
Here the simulator has only forward access. A caller may set an
external bit on the first delivery. The remote identity of
Section~\ref{sec:form} preserves its distribution under a local normal operation with unital adjoint.
Guo, Kitagawa and Liang~\cite[pp.~13--14]{gkl}
discuss online simulation for spatiotemporal inputs. Our scheduling
events carry no location or clock readings.

\paragraph{Physical resources and tasks.}
The batch work~\cite[lines 4904 ff., 5009]{pw-batch} treats active
computation in a closed static setting. In the public-key encryption
work~\cite[lines 41 ff.]{pw-pke}, sequential preparation supports
certified deletion and multi-challenge unclonability. The shared
question is which device-generated information survives deletion.
Here the controller retires a single joint port at collection, and
we prove the estimates and handover law directly.
Batra, Chen, Jain and Zhang~\cite[Corollary~21]{bcjz} treat static
device-independent MPC for a fixed party count with private
authenticated channels and quantum one-way functions. Here the
packets are public and exposure may precede installation.
The delay and storage assumptions of~\cite{bcjk} differ from
retiring a port at collection. The R\'enyi rigidity compiler
of~\cite{akt} transforms sequential trusted preparation into a
device-independent procedure. Our statistical estimates use one
joint question word per site and allow arbitrary normal exterior memory.
Device-independent conference key agreement~\cite{chakraborty}
concerns a shared key. Here even the intermediate edge records
may later be exposed, and the final results are individual lists.
Arora, Kolhe, Leichtle and Rishikesh Singh~\cite{akl} study
stateful device-independent adversaries in coin flipping and
oblivious transfer. Later calls here use disjoint classical stock.
Isolation, authenticated origin, controller coins and irreversible
honest erasure remain assumptions.

\section*{Reproducibility}
Run \texttt{python3 -I -B -W error verify.py} with the Python standard
library. Beside \texttt{main.tex} the script also compares literal
formulas with the source. The receipt exploration separates posts.
The ordered schedule coalesces same-direction sends. At two successive
guards honest rows are copied to all recipients and every corrupt
entry varies independently. Decisions use only local status and
the installed column.
The handover calculation uses an enlarged frozen view. The joint
delivery filter projects an already compared law. The interleaving
count measures tapes at two fixed stages. Other finite checks cover
operator examples, sharing, shifted authentication, checked products,
marker reachability, selector scores, silence and resource bounds.
The general normal-state estimates, asymptotics, security reductions
and composition proof are analytic.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}